\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The cubic norm of a convolution and primes in a fixed residue class},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\wh}{\widehat}

\newcommand{\cH}{\mathcal H}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}

\newcommand{\wt}{\widetilde}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\T}{\mathbb T}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\les}{\mathrel{\ll_{\!o}}}
\newcommand{\ph}{\varphi}

\newcommand{\cc}{\mathcal C}
\newcommand{\cond}{\operatorname{cond}}
\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}

\newcommand{\Prob}{\mathbb P}

\begin{document}
\begin{center}
{\Large\bfseries The cubic norm of a convolution\\[3pt]
and primes in a fixed residue class\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $a$ be a fixed nonzero integer. For $0<\eta<1/96000$
and every $A>0$ we prove
\[
  \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
  \max_{2\le y\le x}
    \abs{\pi(y;q,a)-\frac{\pi(y)}{\ph(q)}}
                         \ll_{a,A,\eta} \frac{x}{(\log x)^A}.
\]
In particular one can take $\eta=10^{-5}$. We impose no
condition on the factorization of the moduli.

For $X=MN$ and $M,N\ge X^\gamma$ we approximate a Dirichlet
convolution of two bounded sequences of lengths $M,N$ by a
Ramanujan expansion with moduli up to $R$ with a smooth
Mellin cutoff at $100R$. The error in the Gowers $U^3$ norm
is at most $X^{o(1)} R^{-1/8}$ for $1\le R\le X^{\gamma/63}$.
A character of conductor just above $R$ shows that the
power of $R$ is sharp for this model.
We use a symmetry between two differences in a mixed cube.
In the application to primes we count simultaneous congruences
in the amplification and retain the linear congruences when
summing over the second column of a matrix of given determinant.
\end{abstract}
\tableofcontents
\clearpage
\section{How far can one keep the residue fixed?}\label{sec:question}

Consider four primes, each of size $x^{1/4}$, and write their
product as $mn$ by pairing them. In
\[
                            mn\equiv a\pmod q
\]
a choice of $n$ determines $m$ as soon as the interval for $m$
is shorter than $q$ and $(q,a)=1$. This can already happen a
little above $\sqrt x$. At these lengths there may be no
averaging left in the progression for $m$. We ask how far one
can go by averaging over all the moduli with the same $a$.

Write $\pi(y;q,a)$ for the number of primes up to $y$ in this
progression and $\psi(y;q,a)$ for the sum of the von Mangoldt
function up to $y$ in the progression.

\begin{thm}\label{th:primes}
Let $a\ne0$ be a fixed integer, $A>0$ and $0<\eta<1/96000$.
For $x\ge3$ we have
\begin{equation}\label{eq:bv}
 \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
 \max_{2\le y\le x}
       \abs{\pi(y;q,a)-\frac{\pi(y)}{\ph(q)}}
            \ll_{a,A,\eta} x(\log x)^{-A}.
\end{equation}
The same estimate holds for $\psi(y;q,a)-y/\ph(q)$
inside the absolute value.
\end{thm}

For example, the upper limit on $q$ can be $x^{0.50001}$.
The estimate is asymptotic and the implied constant can be
ineffective. The maximum in \eqref{eq:bv} is over the endpoint.
Elliott and Halberstam \cite{EH} ask for the maximum over
the reduced classes for each modulus as well, with any fixed
exponent below one. We use a single integer $a$ in two
determinant equations below.

\subsect{Range and rate of saving}
The Bombieri--Vinogradov theorem \cite{Bomb,Vino} gives both
maxima and every logarithmic saving for
$q\le\sqrt x/(\log x)^{B(A)}$. For a fixed class, work beyond
this range includes Bombieri, Friedlander and Iwaniec
\cite{BFI,BFII,BFIII,BFIcorr} and Maynard \cite{MayI}.
In comparing levels, both the set of moduli and the dependence
of the error on the exponent matter. For example, the error
in \cite[Theorem~A]{MayI} for all the moduli in a dyadic
interval depends on its distance from the square-root range.
Karalis and Cleveland \cite[Theorem~1.1(b)]{KC} consider
$Q\le x^{1-\varepsilon}$ and give an error
$\ll\pi(x)(\log x)^{-1/2+\varepsilon}$ at a common endpoint
in the sum of absolute values over $q\sim Q$.

The following comparisons concern the preprints closest to
\eqref{eq:bv}. Our first version of \cite{Column} gave a
qualitative gain. Li \cite{LiFixed} corrected the count of
a free coefficient in that argument and gave the gain
$2^{-2^{319}}$. In \cite{Shears,Column} we obtained
$2^{-2^{52}}$. The four-form treatment of a determinant
in \cite{Complements,Zhou} allows the use of third-order
uniformity. In \cite{Complements} we gave the gain $10^{-17}$.
Zhou \cite[Theorem~1.1]{Zhou} gave the range
$0<\eta<1/96000000$, including $\eta=10^{-8}$.
His choice of a frequency for each shift in a mixed cube and
his analysis of the resulting graph are central to the
argument here. We give proofs of the estimates from these
recent developments that we need for Theorem~\ref{th:primes}.

\subsect{Which part of a convolution should be removed?}
There is a reason to keep the arithmetic of the two factors
of $m$. Take both coefficients to be a character $\chi$
of prime conductor $d$. Every factorization of $m$ has
weight $\chi(m)$. Subtracting a smooth approximation to the
number of factorizations can leave a function with a large
correlation on classes modulo $d$. We want a model for
an arbitrary pair of coefficients, with a bound on the error
in terms of the last modulus included.

We write $e(t)=\exp(2\pi i t)$, $e_q(t)=e(t/q)$, and
$m\sim M$ for $M<m\le 2M$. For a finite abelian group
use normalized averages. With $\cc$ denoting conjugation put
\[
 \norm f_{U^r}^{2^r}=
    \E_{x,h_1,\ldots,h_r}
       \prod_{\omega\in\{0,1\}^r}\cc^{|\omega|} f(x+\omega\cdot h).
\]
We use the Gowers norms \cite{Gowers} for $r=2,3$.
For a prime $p$ write
$\wh f(\xi)=\E_{x\in\F_p} f(x)e_p(-\xi x)$.
We identify an integer function supported in $(-p/2,p/2)$
with its function on $\F_p$, using centred representatives.
Write $\Delta_h f(x)=f(x)\ov{f(x+h)}$. Thus
\begin{equation}\label{eq:norms}
  \norm f_{U^2}^4=\sum_\xi|\wh f(\xi)|^4,\qquad
  \norm f_{U^3}^8=\E_h\norm{\Delta_h f}_{U^2}^4.
\end{equation}
A mixed cube average is bounded by the product of the
corresponding norms, by repeated Cauchy--Schwarz. This
also holds on $\R$ with Lebesgue measure for bounded
compactly supported functions.

Let $X=MN$ and take
\[
       C(y)=\sum_{\substack{m\sim M,\ n\sim N\\ mn=y}} a_m b_n .
\]
Fix real smooth functions $\Psi,\Phi$, compactly supported in
$(1/2,5)$ and $(-1,1)$, equal to one on $[1,4]$ and
$[-1/4,1/4]$, respectively. Set
\[
  \mathfrak c_k(b)=\sum_{u\bmod k}^{*} e_k(ub),\qquad
  K_T(w)=\int_\R \Phi(t/T)e(tw)\dd t ,
\]
where the star denotes units. With $T_R=100R$ put
\begin{equation}\label{eq:model}
 G_R(n)=\Psi(n/X)
    \sum_{k\le R}\sum_{y\ge1}\frac{C(y)}y
     \mathfrak c_k(n-y) K_{T_R}(\log(n/y))\qquad(n>0)
\end{equation}
and set $G_R(n)=0$ for $n\le0$. This is the convolution
model in \cite{Column,LiFixed,Zhou} with a Mellin cutoff
linear in $R$. Each unit $u$ in the sum for $\mathfrak c_k$
tests the frequency $u/k$. The kernel restricts the ratio
$n/y$ close to one.

\begin{thm}\label{th:model}
Fix $0<\gamma\le 1/2$ and let $M,N\ge X^\gamma$,
$4000X<p<8000X$ with $p$ prime. For $1\le R\le X^{\gamma/63}$
and every $\eps>0$, for sufficiently large $X$,
\begin{equation}\label{eq:sharp}
 R^{-1/8}\ll
     \sup_{|a_m|,|b_n|\le1}\norm{C-G_R}_{U^3(\F_p)}
               \ll_\eps X^\eps R^{-1/8}.
\end{equation}
The constants may depend on $\gamma,\Psi,\Phi$.
\end{thm}

The exponent $1/8$ concerns this particular approximation.
The character example will prove the lower bound in
Section~\ref{sec:model}. The upper bound involves two
different uses of a denominator. In a graph of frequencies,
a small denominator forces the same label to recur.
In the model, a prime power appearing at the top of a
denominator has to occur at four or more vertices of a cube.
These two observations allow us to compare the model at $R$
to the one at the much larger cutoff $X^{\gamma/3}$.

\subsect{From the norm to primes}
Return to the product at the beginning, now with arbitrary
coefficients on the four factors. Write $Y=\sqrt x$.
For a convolution on the $m$ side, of scale $M\asymp Y$,
we can use $\gamma=3/10$ and $R=M^{1/270}$.
The bound in \eqref{eq:sharp} then gives
$M^{-1/2160+o(1)}$ for the cubic norm of the remainder.
On the other hand, with $L=Y^{1/24000}$, the amplification
below needs a bound $Y^{-1/2200}$. The gap between $2160$ and
$2200$ allows the interval restrictions in this step.

Why do these exponents suffice? After three applications of
Cauchy's inequality, a term has two columns $v,w$ with
$\det(v,w)=D\ne0$. At one stage the cost of a small minor
is proportional to its reciprocal. We sum that reciprocal
in one factor of Cauchy's inequality and keep the minor
itself in the other. We also evaluate the cost of simultaneous
congruences before counting repeated directions. When two
pairs have just one direction in common, we retain the two
unmatched functions for the uniformity estimate. The details
of this count occupy Sections~\ref{sec:squares}
and~\ref{sec:directions}.

Given a primitive $v$, the possible $w$ form a progression
of step $v$. The residue of $w$ can therefore be essential
even when the period of the residue conditions is large.
In Sections~\ref{sec:fibre}--\ref{sec:constant} we keep a
single character of those conditions through the Fourier
expansion along $v$. It selects one frequency class. This
lets us sum the nonconstant terms without a factor equal
to the period. The constant term uses the small support of
two functions after imposing divisibility. The resulting
estimates allow $Q/Y$ and the ratio of the longer product
scale to $Y$ to be as large as $L^\rho$ for fixed
$\rho<1/2$. Thus the gain in the exponent of $x$ can
approach $1/(2\cdot24000\cdot2)$.

Sections~\ref{sec:labels}--\ref{sec:model} give the proof of
Theorem~\ref{th:model} independently of the application.
We return to progressions in Section~\ref{sec:boxes}.
In Section~\ref{sec:projection} we treat $G_R$ using the
estimate of Bettin and Chandee \cite{BC}. We also give
a separate estimate for the model with the class chosen
independently at each modulus. The reduction of primes
to the central products is in
Section~\ref{sec:primes}. The reduction uses the distribution
estimates of Fouvry and Radziwi\l\l{} \cite{FR} and Maynard
\cite{MayI} in ranges with fixed margins.

\subsect{Conventions}
The symbol $\les$ permits a factor $X^{o(1)}$ or $Y^{o(1)}$
in upper bounds, according to the large parameter in use.
This means that we allow a constant times any positive fixed
power of that parameter. Constants can depend on fixed
exponents and comparison constants, fixed smooth functions
and, in the application, $a$. All terminating decimals in
the proof are exact. A one-bounded function has modulus at
most one. We write $\norm{\cdot}_{\T}$ for distance to
the nearest integer, $\T=\R/\Z$, and $\ov n$ for a modular
inverse when used in a residue class.

\section{Counting equal labels}\label{sec:labels}

If many pairs of integers $r,s$ satisfy
\begin{equation}\label{eq:edge}
       \norm{(s-r)(g(s)-f(r))-b}_{\T}\le 1/N,
\end{equation}
how many $s$ must have the same $g(s)$? Our labels will be
multiples of $1/p$, with $p\asymp MN$. The error $1/N$ in
\eqref{eq:edge} is large relative to this spacing. We use
three left neighbours of a right vertex to recover its label
at the finer scale. The underlying approximation argument is
due to Zhou \cite[Lemmas~6.1--6.4]{Zhou}. We count over all
the triples obtained by taking a consecutive pair and a
more distant neighbour.

\begin{lem}[Recurrence on a grid]\label{lem:recurrence}
Suppose $\cS\subset [1,4M]\cap\Z$ has size at least $dM$,
$0<d\le1$ and $d^3M\to\infty$.
\begin{enumerate}
\item[(i)] If $\norm{\alpha s+\beta}_{\T}\le E=o(d)$ on $\cS$,
there is a reduced fraction $a/q$, $1\le q\ll d^{-1}$, with
$|\alpha-a/q|\ll E/(qdM)$, and $\cS$ lies in one residue
class modulo $q$.
\item[(ii)] Suppose instead that $E=o(d^7)$ and on $\cS$ we have
\[
  \norm{\alpha s^2+\beta s+\zeta}_{\T}\le E,\qquad
  \norm{t g(s)-\alpha s-\beta'}_{\T}\le E/M ,
\]
where $t,p$ are positive integers and $g(s)\in p^{-1}\Z/\Z$.
Then the number of labels $g(s)$ on $\cS$ is at most
\[
                   M^{o(1)}d^{-1}(t+pE/M).
\]
\end{enumerate}
\end{lem}

\begin{proof}
We include the proof of \cite[Lemmas~6.1--6.3]{Zhou}.
For (i) only $dM\to\infty$ is needed. By Dirichlet approximation
take $q\le\lceil 64M\rceil$ with $|\alpha-a/q|\le1/(64Mq)$.
All the $as/q$ lie in an arc of length at most $2E+1/(8q)$.
This leaves $O(1+qE)$ classes and each has $O(M/q)$ points.
Thus $1/q\gg d$ and then $qE=o(1)$ leaves just one class.
The variation of $(\alpha-a/q)s$ is less than $1/8$,
so is at most $2E$ on this class in $\cS$. The two extreme
points there are separated by $\gg qdM$.

For (ii), one positive difference $j\ll1/d$ occurs at least
$\gg d^2M$ times, by counting consecutive gaps. Another
$H\gg dM$ occurs at least as often up to a constant, by
taking points from opposite outer quarters of the ordered set.
For $l=j,H$, subtract the two quadratic values and apply (i).
This gives
\[
     2l\alpha=b_l/q_l+O(E/(d^2M)),\qquad q_l\ll d^{-2}.
\]
Reduce $b_j/(2j q_j)$ to $a/Q$. Since $Q\ll d^{-3}$, the
two fractions $2Ha/Q$ and $b_H/q_H$ agree. Indeed their
distance is $O(E/d^2)=o(d^5)$, less than the spacing for
distinct fractions with these denominators. We have
\[
     \alpha=a/Q+\alpha_1,\qquad |\alpha_1|M^2\ll E/d^3.
\]
Multiply the quadratic by $Q$. The linear test for $Q\beta$
has error $O(QE/d^3)=o(d)$. By (i),
$\beta=b/(qQ)+\beta_2$ with $(b,q)=1$, $q\ll1/d$,
$|\beta_2| M\ll E/(qd^4)$, and $s$ is in one class modulo $q$.

On this class the rational part of the quadratic changes
by multiples of $1/Q$. On $\cS$ these changes have distance
$O(E/d^4)=o(1/Q)$ to an integer, hence are integers. The
remaining real polynomial $\alpha_1s^2+\beta_2s+\zeta$
has variation $o(1)$ on $[1,4M]$ and therefore lies in one
interval of length $2E$ on $\cS$. For $s=s_0+qn$ with
$s_0,s\in\cS$ we have
\[
                a q^2 n^2+(2a q s_0+b)n=0\pmod Q .
\]
At a prime dividing $q$ the second factor after extracting
$n$ is a unit. At any other prime $\ell\mid Q$ the leading
coefficient is a unit. If $\ell^k\Vert Q$, there are in the
latter case at most two classes of roots modulo
$\ell^{\lceil k/2\rceil}$. Otherwise interpolate the leading
coefficient at three roots in distinct such classes. Each
term is divisible by $\ell$ since the product of its two
denominator differences has valuation less than $k$.
By the Chinese remainder theorem the number $D$ of occupied
classes modulo $qQ$ is at most $2^{\omega(Q)}\sqrt Q$,
where $\omega$ counts distinct prime factors.

The inverse image of the real interval in $[1,4M]$ consists
of at most two intervals. Let $J$ be the greater length.
Since $D\ll Q^{2/3}\ll d^{-2}=o(dM)$, counting points gives
\[
  dM\ll D(1+J/(qQ)),\qquad J\gg dM qQ/D.
\]
The bound $D^2\le M^{o(1)}Q$ and $J\le4M$ give
$D\le M^{o(1)}/d$ and $D/J\le M^{o(1)}/(dM)$.
By a second difference over the longer interval,
$|\alpha_1|\ll E/J^2$. Within each interval and class the
possible $t g(s)$ thus lie in an arc of length $O(E/J)$.
Its inverse image under multiplication by $t$ contains
$O(t+p E/J)$ grid points. Summing proves (ii).
\end{proof}

\begin{prop}\label{prop:labels}
Let $X=MN$, $X^\gamma\le M\le N$, $p\asymp X$ and
$X^{-\gamma/26}\le\rho\le1/\log X$.
Take a bipartite graph on subsets of $[1,M]\cap\Z$ and
$[1,4M]\cap\Z$, with at least $\rho M^2$ edges.
Suppose \eqref{eq:edge} holds on the edges with a common
$b\in\T$, labels $f(r)\in\T$ and $g(s)\in p^{-1}\Z/\Z$.
There are at least
\[
                             X^{-o(1)}\rho^{10}M^2
\]
ordered pairs of distinct right vertices with equal labels.
\end{prop}

\begin{proof}
The choice of the left block is made so that the error
after combining two affine tests will be smaller than the
density of their common right neighbours. Put $B=\log X$ and
$W=\lfloor \rho^3 M/B^6\rfloor$. A block of at most $W$
successive left positions carries $\gg\rho WM$ edges.
Discard the right vertices of degree below $c\rho W$ in
this block, with $c>0$ small enough. A dyadic range of
degrees $[\lambda W,2\lambda W)$ carries $\gg\rho WM/B$
edges. Write $\kappa M$ for the number of vertices in it.
Thus
\begin{equation}\label{eq:degree}
       \kappa\le4,\qquad \rho\ll\lambda\le1,\qquad
                               \kappa\lambda\gg\rho/B .
\end{equation}

Fix one of these right vertices $s$ of degree $d_s$.
Let $J$ be the distance between neighbours of ranks closest
to $d_s/4$ and $3d_s/4$. Among the consecutive pairs
$r_0<r_1$ between them there are $\gg d_s$ with gap
$t\ll J/d_s$. For each of these pairs at least one of the
outer quarters supplies $\gg d_s$ neighbours $r_2$ with
$|l|=|r_2-r_0|\ge J/2$. Consequently
\begin{equation}\label{eq:ratios}
             t\ll1/\lambda,\qquad |l|\le W,\qquad
             \frac t{|l|}\ll\frac1{\lambda W}.
\end{equation}
Each $s$ supplies $\asymp\lambda^2 W^2$ triples. The upper
bound holds because $r_0,r_1$ must be consecutive in its
list. There are $O(W^2/\lambda)$ possible triples overall.
For a triple $T$ let $\cS_T$ be the vertices supplying it.
Keep those triples for which
\[
              |\cS_T|\ge d M,\qquad d=c_0\kappa\lambda^3 ,
\]
where $c_0>0$ is a sufficiently small constant.
We retain $\gg\kappa M\lambda^2 W^2$ incidences.

For $s\in\cS_T$ subtract the test at $r_0$ from each
of the other two. Thus
\[
       tg(s)=P_1(s)+e_1(s),\qquad lg(s)=P_2(s)+e_2(s)
                         \quad\text{in }\T,
\]
with $P_i$ real affine and $|e_i|\le2/N$. In particular
$lP_1-tP_2$ has distance $O(W/N)=o(d)$ to the integers
because $d\gg \rho^3/B$. By Lemma~\ref{lem:recurrence}(i),
the arguments are in one class modulo the approximating
denominator. The residual linear term varies by
$O(W/(Nd))=o(1)$ there. Thus $te_2-le_1$ is the restriction
of a single real affine function $P_3$ to $\cS_T$.
It follows that
\[
        tg(s)=\alpha s+\beta'+O(t/(|l|N))\pmod1,\qquad
                    \alpha s+\beta'=P_1(s)-P_3(s)/l .
\]
Use the original test at $r_0$ multiplied by $t$.
The quadratic is $(s-r_0)(\alpha s+\beta'-tf(r_0))-tb$,
where we take real lifts of the constants. By
\eqref{eq:ratios}, both errors in Lemma~\ref{lem:recurrence}(ii)
are admissible with
\[
     E=C M/(\lambda W N)\ll B^6/(\lambda\rho^3 N).
\]
Indeed $E/d^7\ll B^{13}\rho^{-25}/N=o(1)$ since
$25\gamma/26<1/2$, and $d^3M\to\infty$.

The lemma bounds the number of labels on $\cS_T$ by
$X^{o(1)}d^{-1}\lambda^{-1}\rho^{-3}$. Thus the number of
ordered pairs with equal labels there is at least
\[
             X^{-o(1)}|\cS_T|\, M d^2\lambda\rho^3 .
\]
Sum this over all retained triples. A pair is counted at most
$O(\lambda^2 W^2)$ times, by the upper bound for a single
vertex. Dividing by this multiplicity leaves at least
\[
 X^{-o(1)} M^2\kappa d^2\lambda\rho^3
              \gg X^{-o(1)} M^2\kappa^3\lambda^7\rho^3
              \gg X^{-o(1)} M^2\rho^{10}
\]
pairs by \eqref{eq:degree}. Removing the diagonal costs $O(M)$,
which is admissible since $M\rho^{10}\ge X^{16\gamma/26}$.
\end{proof}

\section{The two differences of the coefficient sequence}\label{sec:mixed}

For the convolution in Theorem~\ref{th:model} write
\[
  \cU(C;F)=\E_{x,h_1,h_2,h_3\in\F_p} C(x)
    \prod_{\substack{\omega\in\{0,1\}^3\\\omega\ne0}}
                       \cc^{|\omega|}F(x+\omega\cdot h).
\]
We follow Zhou \cite[Proposition~7.1]{Zhou} in estimating
this expression directly. The point here is that after
squaring, a fourfold product of the $b_n$ has two
interchangeable differences. Keeping the product gives a
second Fourier square without a further use of Cauchy's
inequality. In particular we will use $X^{-2\sigma}$ for
the mean density of edges where the extra square would
give $X^{-4\sigma}$.

\begin{prop}\label{prop:mixed}
Suppose $X=MN$, $X^\gamma\le M\le N$ and $4000X<p<8000X$
with $p$ prime. Let $a_m,b_n,F$ be one-bounded, with
$\norm F_{U^2}\le X^{-u}$. For fixed positive $\sigma,u$ with
\[
                   2\sigma<\gamma/26,\qquad 21\sigma<4u,
\]
we have
\[
             |\cU(C;F)|\les X^{-\sigma/2}\norm F_{U^3}^4 .
\]
\end{prop}

\begin{proof}
Set $A_h(x)=C(x)\ov{F(x+h)}$ and $B_h=\Delta_h F$.
Taking the Fourier transform on a face of the cube gives
\[
       \cU(C;F)=\E_h\sum_\xi
              \wh A_h(\xi)\ov{\wh B_h(\xi)}|\wh B_h(\xi)|^2 .
\]
On $|\wh B_h(\xi)|<X^{-\sigma/2}$ use the threshold on
one factor. Cauchy's inequality bounds this contribution by
\[
 X^{-\sigma/2}
   \left(\E_h\sum_\xi|\wh A_h(\xi)|^2\right)^{1/2}
   \left(\E_h\sum_\xi|\wh B_h(\xi)|^4\right)^{1/2}
                   \les X^{-\sigma/2}\norm F_{U^3}^4
\]
by Parseval, the divisor bound and \eqref{eq:norms}.

Let $\cH$ be the set of rows with a surviving frequency.
For each such $h$ choose a survivor $\xi(h)$ maximizing
$|\wh A_h|$ on the survivors in the row, and put
\[
              D=\E_h\ind_{\cH}(h)|\wh A_h(\xi(h))|^2 .
\]
Values of $\xi$ outside $\cH$ may be assigned arbitrarily.
The remaining contribution is at most $D^{1/2}\norm F_{U^3}^4$,
since $(\sum_\xi|\wh B_h|^3)^2\le\sum_\xi|\wh B_h|^4$.
For any $\xi_0$, Parseval in $h$ gives
\begin{align}
 \Prob_h(h\in\cH,\ \xi(h)=\xi_0)
    &\le X^\sigma \E_h|\wh B_h(\xi_0)|^2\notag\\
    &=X^\sigma\sum_\lambda
           |\wh F(\lambda)|^2|\wh F(\lambda-\xi_0)|^2
       \le X^{-4u+\sigma}.                                      \label{eq:atom}
\end{align}

\subsect{Keeping the autocorrelation}
Let $\E_m$ mean the normalized average over $m\sim M$.
Apply Cauchy's inequality to the sum in $m$ in the definition
of $D$, using $MN\asymp p$. We get
\[
 D\ll\E_{m,h}\ind_{\cH}(h)
    \abs{N^{-1}\sum_n b_n\ov{F(h+mn)} e_p(-mn\xi(h))}^2 ,
\]
where $b$ is extended by zero on $\Z$. Put
\[
       W_k(t)=N^{-1}\sum_n b_{n+k}\ov b_n e(nt),\qquad
       \chi_z(h)=\ind_{\cH}(h)e_p(z\xi(h)).
\]
Open the square at $n+k,n$. The average in $h$ is that of
$B_{mk}(h+mn)\ov{\chi_{mk}(h)}$. Hence the bound is a
constant times
\[
   \E_m\frac1N\sum_k\sum_\lambda
       \wh B_{mk}(\lambda)\ov{\wh\chi_{mk}(\lambda)}
                                              W_k(m\lambda/p).
\]
Here and below we can take $|k|\le 2N$. Cauchy's inequality
with $\sum|\wh B_{mk}|^2\le1$ gives
\begin{equation}\label{eq:corr}
 D^2\ll\E_m\frac1N\sum_k\sum_\lambda
            |\wh\chi_{mk}(\lambda)|^2 |W_k(m\lambda/p)|^2 .
\end{equation}
The Fourier coefficients of the second square have the
symmetry
\[
 |W_k(t)|^2=N^{-1}\sum_v w(k,v)e(vt),\qquad
 w(k,v)=N^{-1}\sum_n b_{n+k+v}\ov b_{n+v}\ov b_{n+k} b_n=w(v,k).
\]
By orthogonality the sum of $|\wh\chi_{mk}(\lambda)|^2
e_p(vm\lambda)$ over $\lambda$ is
\[
   \E_h\ind_{\cH}(h)\ind_{\cH}(h+mv)
                       e_p(km(\xi(h+mv)-\xi(h))).
\]
Thus on summing first over $k$ we recover $|W_v|^2$.
More precisely let $\mu_v$ be the image of the average in
$(m,h)$, restricted to $h,h+mv\in\cH$ without renormalizing,
under the map
\[
               (m,h)\longmapsto
                       m(\xi(h+mv)-\xi(h))/p \quad\text{in }\T .
\]
Then \eqref{eq:corr} becomes
\[
              D^2\ll N^{-1}\sum_{|v|\le2N}
                                 \int_\T |W_v(t)|^2\dd\mu_v(t).
\]

Partition $\T$ into equal intervals $I$ of length comparable
to $1/N$ and at most $1/N$. On each, compare $W_v$ to its
value at a point of at most the mean square there.
Cauchy's inequality for the integral of $W_v'$ gives
\[
 \sum_I\sup_I|W_v|^2\ll
                   N\norm{W_v}_2^2+N^{-1}\norm{W_v'}_2^2\ll1
\]
by Parseval. Hence for suitable $b_v\in\T$,
\begin{equation}\label{eq:arcs}
              D^2\ll N^{-1}\sum_{|v|\le2N}
                     \mu_v([b_v-1/N,b_v+1/N]).
\end{equation}

\subsect{Counting the same label twice}
Suppose $D\ge X^{-\sigma}$. The term $v=0$ in
\eqref{eq:arcs} costs $O(1/N)$. For every remaining $v$
and $a\in\F_p$, take left and right vertices $r,s$ in
$[1,M]$ and $[1,4M]$ for which $a+rv,a+sv$ respectively
belong to $\cH$. Give them labels
$\xi(a+rv)/p,\xi(a+sv)/p$. Join them if $s-r\sim M$
and \eqref{eq:edge} holds with $b=b_v$.
Averaging the edge counts divided by $M^2$ gives
$\gg X^{-2\sigma}$ by substituting $h=a+rv$,
$m=s-r$. Put densities below $X^{-\gamma/26}$ equal to
zero and cap the others at $1/\log X$. The resulting
densities $\rho$ have average at least $X^{-2\sigma-o(1)}$.
By Proposition~\ref{prop:labels} and convexity we count
at least
\[
                X^{-20\sigma-o(1)}p N M^2
\]
ordered pairs of distinct right vertices with equal labels
over these graphs.

Given the corresponding rows $h_1,h_2$ in $\cH$, the
integer $(s-s')v$ is fixed by its residue $h_1-h_2$,
since its modulus is at most $8MN<p/2$. This nonzero
integer has $X^{o(1)}$ factorizations. For each there are
$O(M)$ translations of $s,s'$, and $a$ is determined.
Since $p\asymp MN$, the probability that two independent
uniform rows belong to $\cH$ and have the same frequency
is at least $X^{-20\sigma-o(1)}$. This contradicts
\eqref{eq:atom} when $21\sigma<4u$, proving the result.
\end{proof}

\section{Exact denominators on the cube}\label{sec:levels}

We next compare models at different cutoffs. The triangle
inequality over the moduli would be too expensive. We will
use a fourth power sum over exact Fourier denominators.
A related use of four vertices for squarefree denominators
occurs in Fornal, Fragkos, Krause, Lacey, Mousavi and Sun
\cite[proof of Proposition~2.1, pp.~8--10]{FF}.
See also Fornal and Krause
\cite[Proposition~3.2 and Lemma~3.3]{FK}.
Here we keep the norms of the individual components and
include every layer of a prime power.

\begin{lem}\label{lem:levels}
For $1\le k\le R$ let $f_k$ have period $k$ with Fourier
frequencies all of reduced denominator $k$. On a common
period, with normalized measures,
\[
          \norm{\sum_k f_k}_{U^3}
             \le R^{o(1)}\left(\sum_k\norm{f_k}_{U^3}^4\right)^{1/4}.
\]
\end{lem}

\begin{proof}
A nonzero complete average in the expansion over the eight
vertices requires reduced fractions $\alpha_\omega$ of
denominators $k_\omega$ with
\begin{equation}\label{eq:relations}
       \sum_{\omega\in\{0,1\}^3}(-1)^{|\omega|}
                        \alpha_\omega(1,\omega)=0\quad\text{in }\T^4 .
\end{equation}
For a prime $\ell$ dividing some $k_\omega$, multiply by
the least common multiple of the denominators and reduce
modulo $\ell$. Precisely the vertices where the valuation
is maximal have nonzero coefficient in this relation.
Any three distinct rows $(1,\omega)$ are independent over
every field. Indeed, on the line through two cube vertices
a coordinate where they differ forces the parameter of any
cube vertex to be zero or one. Thus at least four vertices
attain the maximum. In particular every nonempty set
\[
                     S_{\ell,j}=\{\omega:\ell^j\mid k_\omega\},
                      \qquad j\ge1 ,
\]
contains at least four vertices.

For each subset $S$ of size at least four, form the product
$D_S$ of the primes $\ell$ counted once for each $j$
with $S_{\ell,j}=S$. Then
$k_\omega=\prod_{S\ni\omega}D_S$. By the mixed cube
inequality it suffices to sum $\prod_\omega\norm{f_{k_\omega}}_{U^3}$
over these tuples. Enlarge the sum by allowing the $D_S$
to range independently up to $R$ and taking $f_k=0$
for $k>R$. A variable $D_S$ occurs in $|S|$ factors.
Apply H\"older in this variable with exponent $|S|$ and
bound each resulting counting norm by its fourth norm.
Iterate. At each vertex the fourth norms combine to give
\[
 \left(\sum_{(D_S)_{S\ni\omega}}
     \norm{f_{\prod_{S\ni\omega}D_S}}_{U^3}^4\right)^{1/4}
       \le R^{o(1)}\left(\sum_k\norm{f_k}_{U^3}^4\right)^{1/4}
\]
by the divisor bound of fixed order. Take the eighth root.
The same summation of products applies to any nonnegative
numbers in place of the individual norms.
\end{proof}

\subsect{The conductor inside a denominator}
For a primitive Dirichlet character $\chi$ of conductor
$d$ and $k=dr$, set
\[
       P_{k,\chi}(x)=k^{-1/2}\sum_{a\bmod k}^* \chi(a)e_k(ax).
\]
Its frequencies have exact denominator $k$, including
when $d=1$. The order-three character estimate we need is
a case of Pei \cite[Proposition~B.1]{Pei}, who proves
the estimate at every order and gives the size on each
prime power up to constants depending on the order.
See also \cite[\S8]{Zhou}. We give an elementary proof, starting with
the quadratic fibres in \cite{Fibres}. There the eighth
power is bounded by $\tau(q)\nu$, with $\nu$ defined below.
We keep the regular fibres separate to get a square of
$\nu$.

\begin{lem}\label{lem:fibres}
Suppose $|f|\le1$ on $\Z/q\Z$ and $f(xy)=f(x)f(y)$ for
all $x,y$ in this ring. Put $\nu=\max_\xi|\wh f(\xi)|$,
with normalized Fourier transform. Then
\[
       \left(\frac{\ph(q)}q\right)^6\nu^2
             \le\norm f_{U^3}^8\le\tau(q)^2\nu^2 ,
\]
where $\tau$ is the divisor function.
\end{lem}

\begin{proof}
First take $q=\ell^a$ with $\ell$ prime, $a\ge1$ and
$f=\chi$ primitive. By the Gauss sum formula $\nu^2=1/q$.
For the lower bound the step zero in \eqref{eq:norms}
contributes at least $q^{-1}(\ph(q)/q)^4$.

Write $d_0=k'-h$, $r(z)=z(z+d_0)$ and $t=r(h)=hk'$.
With $z=x+h$ we have $x(x+h+k')=r(z)-t$ and
$(x+h)(x+k')=r(z)$. Thus
\[
 \norm\chi_{U^3}^8=\E_{h,k'}|A_{d_0}(hk')|^2,\qquad
 A_{d_0}(t)=\E_z\chi(r(z)-t)\ov{\chi(r(z))}.
\]
Put $K(s)=\#\{z:r(z)=s\}$ at fixed $d_0$.
The function $A_{d_0}$ is the normalized convolution of
$\chi(-\,\cdot\,)$ with $K\ov\chi$, so
\[
 \E_t|A_{d_0}(t)|^2\le q^{-1}\E_s K(s)^2,\qquad
 \E_{d_0,s} K(s)^2=1+a(1-1/\ell).
\]
For the identity count $(z-h)(z+h+d_0)=0\bmod q$.
At fixed $h$ the two factors are independent and uniform
in $z,d_0$, and the number of ordered pairs with product
zero is $\sum_{u\bmod q}(u,q)$.

Let $w=v_\ell(2)$. If $\ell^{w+1}\nmid h+k'$, one of the
two factors in the fibre of $r(h)$ has valuation at most
$w$, since they differ by $h+k'$. The other is divisible
by $\ell^{a-w}$. Thus $K(r(h))\le2\ell^w$. For such
$h,k'$ the total contribution is at most
$2\ell^w(1+a(1-1/\ell))/q$ by the two averages.
At $a=1$ all fibres have size at most two and this finishes
the proof with $2$ in place of $2\ell^w$. At $\ell=2$,
$a\le3$ the trivial bound suffices.

Suppose now that $\ell^{w+1}\mid h+k'$. For a nonzero
summand both $s=r(z)$ and $s-t$ are units. Since
$s-t=(z-h)(z+h+d_0)$,
\[
                 v_\ell(2z+d_0)=v_\ell(2(z-h)+h+k')=w.
\]
If $b=v_\ell(t)<a-2w-1$, put $H=\ell^{a-b-w-1}$.
For $s'=r(z+jH)$ the unit conditions persist, and
\[
     \frac{1-t/s'}{1-t/s}
       =1+\frac{t(s'-s)}{s'(s-t)}
       \equiv 1+\frac{tjH(2z+d_0)}{s(s-t)}\pmod{\ell^a}
\]
since $\ell^a\mid tH^2$. The coefficient of $j$ has
valuation $a-1$. Primitivity makes the character nontrivial
on the subgroup $1+\ell^{a-1}\Z/\ell^a\Z$.
Averaging these translations over $j\bmod\ell$ gives zero.

At $\ell=2$ it remains to pay for $2^{a-3}\mid hk'$.
Its probability is $4(a-1)/q$ by the product count above.
The total is at most $6a/q\le(a+1)^2/q$ for $a\ge4$.
For odd $\ell$ pay $(1+a(1-1/\ell))/q$ for $q\mid hk'$.
If $v_\ell(hk')=a-1$, both $h,k'$ are multiples of $\ell$
since $\ell\mid h+k'$. Each of the $a-2$ possible pairs
of valuations has probability $(\ell-1)^2/(\ell q)$,
and $u=hk'/\ell^{a-1}\bmod\ell$ is then uniform on the
units. Since $\ell\mid d_0$, the average $A_{d_0}(hk')$ is
\[
          \ell^{-1}\sum_{z\bmod\ell}^*e_\ell(cu/z^2)
\]
for a fixed unit $c$. Its mean square over $u\ne0$ is
$(\ell+1)/\ell^2\le2/\ell$, by orthogonality using
$z'=\pm z$ and subtracting the term at zero.
This costs at most $2(a-2)/q$. In all we get at most
$(5a-1)/q\le(a+1)^2/q$ for $a\ge2$.

Finally a nonzero $f$ has $f(1)=1$ and splits into a product
on the prime powers by the Chinese remainder theorem.
Both quantities in the comparison multiply. On a prime
power either $f(0)=1$ and $f$ is constant, or $f(0)=0$
and nilpotence forces $f$ to vanish on the nonunits.
In the latter case its restriction to the units is a
character. If nonprincipal it is lifted from a primitive
one of positive prime-power conductor, preserving both norms.
For the principal character $\nu=1-1/\ell\ge1/2$ and
$\nu^8\le\norm f_{U^3}^8\le1$. This proves the lemma.
\end{proof}

\begin{lem}\label{lem:local}
On the respective periods one has
\[
       \norm\chi_{U^3}^8\le\tau(d)^2/d,\qquad
       \norm{P_{k,\chi}}_{U^3}\ll_\eps k^\eps d^{-1/8}.
\]
\end{lem}

\begin{proof}
The first assertion is Lemma~\ref{lem:fibres} for a primitive
character. For the second assertion, remove coprimality
to $r$ by
M\"obius inversion and apply the primitive Gauss sum formula.
With $\tau(\chi)=\sum_{b\bmod d}\chi(b)e_d(b)$ this gives
\begin{equation}\label{eq:gauss}
 P_{k,\chi}(x)=\frac{\tau(\chi)}{\sqrt k}
      \sum_{l\mid(r,x)}l\,\mu(r/l)\chi(r/l)\ov{\chi(x/l)}.
\end{equation}
In fact the term for $r/l$ in the inversion has a complete
sum modulo $ld$. Summing the lifts first requires $l\mid x$.
The norm of $\ind_{l\mid x}\ov{\chi(x/l)}$ is
$l^{-1/2}\norm\chi_{U^3}$ on a multiple of $ld$, since
the cube requires all four variables divisible by $l$.
Use $|\tau(\chi)|=\sqrt d$ and
$\sum_{l\mid r}\sqrt{l/r}\le\tau(r)$, where $\tau(r)$
denotes the divisor function.
\end{proof}

\subsect{Including the real frequency}
For $f_t(y)=\Psi(y)e(t\log y)$ on $y>0$, zero elsewhere,
we have
\begin{equation}\label{eq:real}
              \norm{f_t}_{U^3(\R)}^8
                 \ll \frac{\log^3(2+|t|)}{1+|t|}.
\end{equation}
For fixed $h_1,h_2,h_3$ the derivative in $y$ of the third
difference of $\log y$ is, up to sign, $6h_1h_2h_3$ times
the average of $(y+u\cdot h)^{-4}$ over $u\in[0,1]^3$.
On the interval where all vertices are in $[1/2,5]$ this
derivative is monotone and has modulus $\gg |h_1h_2h_3|$.
The first derivative estimate with the bounded variation
of the amplitude gives $O(\min(1,1/|t h_1h_2h_3|))$ for
the integral. Integrating over the bounded steps proves
\eqref{eq:real}.

\begin{prop}\label{prop:tail}
Let $4000X<p<8000X$ be prime, $R,T\ge1$ and
$R^4(1+T)\le X^{1-\delta}$ for a fixed $\delta>0$. Consider
\[
  G(n)=\Psi(n/X)\sum_{k=dr\le R}\ \sum_{\chi\bmod d}^*
     P_{k,\chi}(n)\int_{-T}^T B_{r,\chi}(t)e(t\log n)\dd t
\]
on $n>0$, zero elsewhere, with the star now denoting
primitive characters. Assume for each $r$ that
\begin{equation}\label{eq:mass}
       \sum_{d\le R/r}\ \sum_{\chi\bmod d}^*
                 \int_{-T}^T|B_{r,\chi}(t)|\dd t\les r^{-1/2}.
\end{equation}
If the coefficients vanish unless $\max(k,1+|t|)\ge Z$
with $1\le Z\le X$, then $\norm G_{U^3(\F_p)}\les Z^{-1/8}$.
\end{prop}

\begin{proof}
In the eighth power we can lift all steps to integers of
modulus at most $5X$, taking differences from the base vertex.
Every other vertex then lies in the same centred system of
representatives. Expand $P_{k,\chi}$ at the eight vertices.
Its Fourier mass is at most $\sqrt k$.
If the frequency vector in \eqref{eq:relations} is nonzero,
some face frequency is nonzero: take the three faces
$\omega_i=1$ and the face $\omega_1=0$. The last frequency
is the base frequency minus the first step frequency.
On a face there are at most four denominators, so some
coordinate of the vector is at distance at least
$1/(2R^4)$ from the integers. Summation by parts in that
coordinate gives an arbitrary power saving, since derivatives
of order $j$ cost $O_j(((1+T)/X)^j)$.
For the zero vector, Poisson summation in the four variables
gives the real integral with the same error quality. All
errors remain negligible after the expansion by \eqref{eq:mass}.

For each choice of the eight components the main term is
the product of the complete average of their periodic factors
and the real integral of their smooth factors, up to
$(X/p)^4$ and phases of modulus one. Indeed the complete
average selects exactly \eqref{eq:relations}.
Apply the mixed cube inequality separately to these two
factors. By Lemma~\ref{lem:local}, \eqref{eq:real} and the
summation in Lemma~\ref{lem:levels}, it suffices to estimate
the fourth norm in $k$ of
\[
  A(k)=\sum_{dr=k} d^{-1/8}\sum_{\chi\bmod d}^*
                 \int_{-T}^T |B_{r,\chi}(t)|(1+|t|)^{-1/8}\dd t .
\]
On the support $d(1+|t|)\ge Z/r$. When raising to the
fourth power first separate the divisors $r\mid k$ at cost
$\tau(k)^3$. Then for fixed $r$ bound the sum of fourth
powers over $d$ by the fourth power of the sum.
By \eqref{eq:mass},
\[
                   \sum_k A(k)^4\les\sum_{r\le R}(r/Z)^{1/2}r^{-2}
                                      \ll Z^{-1/2}.
\]
This proves the assertion.
\end{proof}

\section{Comparison at two cutoffs}\label{sec:model}

We now prove Theorem~\ref{th:model}. Write $B=X^{\gamma/3}$,
so $B^4(1+100B)\ll X^{5/6}$. The cutoff $B$ gives a
strong Fourier bound. We will apply the mixed cube estimate
there and descend to the desired $R$ by
Proposition~\ref{prop:tail}.

\begin{lem}\label{lem:compare}
For $1\le R\le A\le B$ and the coefficients of
Theorem~\ref{th:model},
\[
        \norm{G_R}_\infty\les1,\qquad
                   \norm{G_A-G_R}_{U^3(\F_p)}\les R^{-1/8}.
\]
\end{lem}

\begin{proof}
Expand the reduced residues in the Ramanujan sum in
\eqref{eq:model} by characters modulo $k$. A character is
induced by a unique primitive $\chi\bmod d$, with $k=dr$.
Write $S_{k,\chi}=\sqrt k P_{k,\chi}$. The coefficient
of $P_{k,\chi}(n)e(t\log n)$, inside the factor $\Psi(n/X)$,
is
\[
  B^{(R)}_{r,\chi}(t)
      =\Phi(t/T_R)\frac{\sqrt k}{\ph(k)}
          \sum_y\frac{C(y)}y \ov{S_{k,\chi}(y)}e(-t\log y),
\]
taken to be zero for $k>R$. By \eqref{eq:gauss},
\begin{equation}\label{eq:coeff}
  |B^{(R)}_{r,\chi}(t)|\les r^{-1/2}\ind_{|t|\le T_R}
    \sum_{l\mid r}l
      \abs{\sum_{l\mid y}\frac{C(y)}y\chi(y/l)e(-t\log y)} .
\end{equation}
For $l\mid mn$ write $l_1=(l,m), l_2=l/l_1$, $m=l_1m'$,
$n=l_2n'$. The only remaining test is $(m',l_2)=1$.
For each factorization $l=l_1l_2$ we obtain a product of
two Dirichlet polynomials times a scalar of modulus $1/l$.
The two lengths $V$ are at least $X^\gamma/r$.

For $H=R/r$ and one-bounded $c_v$ we have
\begin{align}
  \sum_{d\le H}\ \sum_{\chi\bmod d}^*\int_{-T_R}^{T_R}
     \abs{\sum_{v\sim V}(c_v/v)\chi(v)e(-t\log v)}^2\dd t
       &\les 1+T_R H^2/V\ll1.                                      \label{eq:hybrid}
\end{align}
Indeed multiply the polynomial by the Fourier transform
of the indicator of an interval of length $1/(3T_R)$,
whose modulus is $\gg1/T_R$ on the range of integration.
Plancherel restricts $\log v$ to a moving interval of this
length. Apply the multiplicative large sieve
\cite[Theorem~7.13]{IK} there, on $O(1+V/T_R)$ consecutive
integers. As each term occurs on a set of measure $1/(3T_R)$,
the result is
$\ll T_R(H^2+V/T_R)\sum_v|c_v/v|^2$. Finally
$T_RH^2/V\le 100B^3/(r X^\gamma)$.

Cauchy's inequality between the two polynomials and the
divisor bound give \eqref{eq:mass} for \eqref{eq:coeff}.
By \eqref{eq:gauss},
$|P_{k,\chi}(n)|\le r^{-1/2}\sum_{l\mid(r,n)}l$.
Summing $r^{-1}\sum_{l\mid(r,n)}l$ gives the supremum
bound on the support. The difference of the two sets of
coefficients vanishes for $k\le R$, $|t|\le25R$.
Apply Proposition~\ref{prop:tail} at the upper cutoff $A$
with $Z=R$.
\end{proof}

\begin{lem}\label{lem:additive}
If $1\le R\le B$, then
\[
    \sup_{\xi\in\R}\abs{\sum_n(C-G_R)(n)e(-\xi n)}
                                  \les X R^{-1/2}.
\]
In particular $\norm{C-G_R}_{U^2(\F_p)}\les R^{-1/4}$.
\end{lem}

\begin{proof}
We detail the linear choice of $T=T_R$ in the approximation
of \cite[\S8.1]{Zhou}. Write $K=K_1$.
For $k\le R$ and $(h,k)=1$, apply Poisson summation in $n$
to the term with phase $e_k(h(n-y))$. After changing
variables to $w=T\log(n/y)$, the contribution to the
transform of $G_R$ at $\xi$ is
\[
  \sum_{\theta\in \xi-h/k+\Z}\sum_y C(y)e(-\xi y)E_y(\theta),
\quad E_y(\theta)=\int_\R K(w)\Psi(ye^{w/T}/X)
                 e^{w/T}e\big(\theta y(1-e^{w/T})\big)\dd w.
\]
On $X\le y\le4X$, the support has $|w|\ll T$.
For $X|\theta|\le2R$, Taylor expansion and rapid decay
of $K$ give
\[
 E_y(\theta)=\Phi(\theta y/T)+O(T^{-1}+X|\theta|/T^2)
                                                 =1+O(1/R),
\]
since $|\theta y/T|\le0.08$. Uniformly we have
\[
        |E_y(\theta)|+y|\partial_y E_y(\theta)|
                      \ll_j (1+X|\theta|/T)^{-j}
\]
by integration by parts. The phase derivative in $w$ has
modulus comparable to $X|\theta|/T$ on the support.
A $y$ derivative on the exponential, multiplied by $y$,
costs $O((X|\theta|/T)|w|)$ there, absorbed by another
integration and decay.

For clarity fix $0<\delta<1/10$. There is at most one
lift with $|\theta|\le R X^\delta/X$ since distinct
lifts have spacing at least $R^{-2}$ and $R^3\le X^{1/2}$.
All others together have negligible contribution by the
last estimate, choosing $j$ sufficiently large. Thus if
a lift lies within $2R/X$, we have the desired approximation.
Otherwise use Dirichlet approximation with upper denominator
$\lfloor X/R\rfloor$. The reduced approximant has
$R<d\le X/R$ and error at most $1/d^2$.

For any interval of products the standard bilinear bound is
\[
      \abs{\sum_{y\in I} C(y)e(-\xi y)}
               \les X(1/M+1/N+1/d+d/X)^{1/2}.
\]
Indeed apply Cauchy's inequality in $n$. After opening the
square the admissible $n$ form an interval for each pair
$m,m'$. Its geometric sum is bounded by
$O(\min(N,1/\norm{(m-m')\xi}_{\T}))$. In each block of at
most $d/2$ consecutive differences the frequencies are
$1/(2d)$-separated. The squared sum is therefore
$\ll NM(1+M/d)(N+d\log(2d))$ for $d\ge2$.
This proves the bound. Apply it both to the original
transform and to any remaining lift, by partial summation
using the derivative estimate. This proves the first assertion.
The second follows from \eqref{eq:norms}, Parseval and
Lemma~\ref{lem:compare}.
\end{proof}

\subsect{The upper bound in Theorem~\ref{th:model}}
Take $J=B^{1/21}=X^{\gamma/63}$, $F=C-G_B$ and
$D=\norm F_{U^3}$. Then
\begin{equation}\label{eq:normsplit}
       D^8=\cU(C;F)-\cU(G_B-G_J;F)-\cU(G_J;F).
\end{equation}
By Lemma~\ref{lem:additive} and the divisor and supremum
bounds, we may apply Proposition~\ref{prop:mixed} after
normalizing by majorants $X^{o(1)}$ at least one.
Take $u$ approaching $\gamma/12$ from below and then
$\sigma$ approaching $\gamma/63$ from below with
$21\sigma<4u$. This is allowed since $2/63<1/26$.
As the losses allow an arbitrary fixed power of $X$,
the first term is $\les J^{-1/2}D^4$.
By Lemma~\ref{lem:compare} the second is $\les J^{-1/8}D^7$.

For the last term the normalized Fourier transform of $G_J$
has first norm $\les J^3$. Indeed there are at most $J^2$
rational frequencies. At fixed $y$ the smooth weight in $n$
has supremum and total variation $O(J)$ by the change
$w=T_J\log(n/y)$, and each modulated interval has Fourier
mass $O(\log p)$ by geometric summation. Sum with weights
$|C(y)|/y$. For one additive character $\psi$ we have
\[
                 |\cU(\psi;F)|\le\norm F_{U^2} D^6.
\]
To see this, average the two parallel faces of the cube
first in their independent base points. Cauchy's inequality
in their two common steps gives a factor $D^8$ in the
squared estimate, from the face containing only $F$.
In the other square take the difference $h$ of the two
base points. The difference of $\psi$ is constant, and
the other three vertices of a parallelogram are independent.
The resulting bound for the square is
\[
             D^8\E_h|\wh{\Delta_h F}(0)|^3
              \le D^8\norm F_{U^2}^2D^4 ,
\]
using Cauchy's inequality, the identity
$\E_h|\wh{\Delta_h F}(0)|^2=\norm F_{U^2}^4$
and \eqref{eq:norms}. Thus \eqref{eq:normsplit} yields
\[
       D^8\les J^{-1/2}D^4+J^{-1/8}D^7+J^{3-21/4}D^6 .
\]
Each possible largest term gives $D\les J^{-1/8}$.
Lemma~\ref{lem:compare} and the triangle inequality give
the upper bound at every $R\le J$.

\subsect{The lower bound}
Choose an odd prime $2R<q\le 4R+2$ and let $\chi$ be the
quadratic character modulo $q$. Put $a_m=\chi(m)$ and
$b_n=\chi(n)$. Then $\sum_y C(y)\ov{\chi(y)}\gg X$ by
counting units. Each fraction of denominator $k\le R$
differs from each nonzero frequency of the character by at
least $1/(kq)$ modulo one. The character has mean zero.
By geometric summation and the same variation bound as
above,
\[
                 \abs{\sum_y G_R(y)\ov{\chi(y)}}
                       \les R^2 q\cdot R\cdot Rq=o(X).
\]
Writing $f=C-G_R$, Cauchy's inequality on the residue
classes gives
\[
  \sum_{b\bmod q}\abs{\sum_{y\equiv b\bmod q}f(y)}^2\gg X^2/q .
\]
The left side equals
$p\sum_{|h|\le5X,\,q\mid h}\E_{x\in\F_p} f(x)\ov{f(x+h)}$,
since these shifts cannot wrap the support. There are
$O(X/q)$ shifts. Hence by H\"older and \eqref{eq:norms},
\[
     \norm f_{U^3}^8\ge p^{-1}
           \sum_{\substack{|h|\le5X\\q\mid h}}
                 \abs{\E_x f(x)\ov{f(x+h)}}^4\gg q^{-1}.
\]
This completes the proof of Theorem~\ref{th:model}.
\hfill$\square$

\section{The central products}\label{sec:boxes}

We now work at the scale $Y=\sqrt x$ of the two groups of
factors in Section~\ref{sec:question}. In the next sections
$L$ is the size of the amplifying primes. Fix $0<\rho<1/2$
and $B_0>0$. Write
\begin{equation}\label{eq:size}
 \begin{gathered}
  L=Y^{1/24000},\qquad E=L^\rho,\qquad
  MN\asymp Y^2,\qquad S=M/Y,\qquad T=Q/Y,\\
        1\ll S\ll E,\qquad (\log Y)^{-B_0}\ll T\ll E .
 \end{gathered}
\end{equation}
We will always place the convolution on the longer side, up
to bounded factors. For $(q,a)=1$ put
\[
 P_{q,W}(l;a)=\frac{1}{\ph(q)}
   \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le W}}
               \ov{\chi(a)}\chi(l).
\]
Here $\cond(\chi)$ is the conductor and all characters
vanish off the units. The example of a character on both
factors of a convolution in Section~\ref{sec:question}
explains why the principal character alone cannot suffice
for arbitrary weights.

\begin{thm}\label{th:central}
Fix an integer $a\ne0$. Let \eqref{eq:size} hold with
$M=M_1M_2$, $\min(M_1,M_2)\ge M^{3/10}$. Let
$\alpha_u,\beta_v,\xi_n$ be supported on
$u\sim M_1,v\sim M_2,n\sim N$, bounded by a fixed power of
the divisor function of their respective arguments.
Put $W=M^{1/2700}$. For some $\kappa>0$ we have
\begin{equation}\label{eq:central}
 \sum_{\substack{q\sim Q\\(q,a)=1}}
 \abs{\sum_{u,v,n} \alpha_u\beta_v\xi_n
       \big(\ind_{uvn\equiv a\bmod q}-P_{q,W}(uvn;a)\big)}
                       \ll Y^{2-\kappa}.
\end{equation}
The constants can depend on the fixed parameters in
\eqref{eq:size}, $a$ and the divisor bound.
\end{thm}

For a sequence $f$ supported on $r\sim R'$ we use the
following interval Siegel--Walfisz condition. For some fixed
$B$, all $A>0$, all $h,d\ge1$, $(b,d)=1$ and intervals
$I\subset (R',2R']$, require
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{r\in I\\(r,h)=1}}
 f(r)\left(\ind_{r\equiv b\bmod d}-\frac{\ind_{(r,d)=1}}{\ph(d)}\right)}
         \ll_A \tau(h)^B R'(\log R')^{-A}.
\end{equation}

\begin{cor}\label{cor:sw}
If one sequence in Theorem~\ref{th:central} satisfies
\eqref{eq:sw} on its own scale, we can replace $P_{q,W}$ by
$P_{q,1}$ in \eqref{eq:central} with right side
$O_A(Y^2(\log Y)^{-A})$ for each $A>0$. The constant
may also depend on those in \eqref{eq:sw}.
\end{cor}

For the proof put $C=\alpha*\beta$ and write $C=F+G_R$
with $X=M$ and $R=M^{1/270}$ in \eqref{eq:model}.
On a prime field with $4000M<p_0<8000M$, Theorem~\ref{th:model}
gives $\norm F_{U^3}\les M^{-1/2160}$.
Indeed $1/270<(3/10)/63$ and the divisor bounds can
be absorbed by subpower factors. The estimate survives
restriction to intervals, by the logarithmic Fourier mass
of an interval and invariance under additive modulation.
Restrict both functions to $(M,4M]$ and split into two
dyads. The following proposition therefore treats $F$
in the progression itself. We return to the projections
and to $G_R$ in Section~\ref{sec:projection}.

\begin{prop}\label{prop:raw}
Assume \eqref{eq:size} and fix $a\ne0$. Let $p_0\asymp M$
be prime with $p_0>10M$. Suppose $F,\xi$ are one-bounded,
supported on $m\sim M,n\sim N$ and
\begin{equation}\label{eq:small}
       \norm F_{U^3(\F_{p_0})}\le Y^{-1/2200}.
\end{equation}
Then for some $\kappa>0$ depending only on the fixed parameters
we have
\begin{equation}\label{eq:raw}
          \cS=\sum_{\substack{q\sim Q\\(q,a)=1}}
           \abs{\sum_{mn\equiv a\bmod q}F(m)\xi_n}\ll Y^{2-\kappa}.
\end{equation}
\end{prop}

We shall use the same uniformity assumption for three and
four distinct directions in the determinant estimate.
When just two directions remain, a divisor count replaces
the uniformity argument.

\section{Simultaneous congruences after the second square}\label{sec:squares}

We start the proof of Proposition~\ref{prop:raw}. We use
the amplification in \cite[\S2]{Column}, with the correction
in \cite[\S4]{LiFixed}. See also \cite[\S9]{Zhou}.
We need a more precise estimate for the number of terms in
the second square. For example, when $S=1$ and $T$ is large,
a bound of one for the number of $m$ in a progression misses
a factor of order $T$ on average. In the second square there
are four such restrictions. We will count two of them
together in a lattice modulo an amplifying prime.

\subsect{The first square}
Choose $\gamma_q$ of modulus one to realize the absolute
values. For fixed $n$, insert an average over primes
$p\sim L$ with $p\nmid n$ and group according to $qp\bmod n$.
The number of primes in the average is $\gg L/\log L$
uniformly. Cauchy's inequality in $n$ and the residue gives
\[
                        \cS^2\les (N^2/L^2)\cW ,
\]
where $\cW$ is the expanded square with weights
$\gamma_{q_1}\ov{\gamma_{q_2}}F(m)\ov{F(m_2)}$ and tests
\begin{equation}\label{eq:first}
   q_1p\equiv q_2\ell\bmod n,\qquad
   mn\equiv a\bmod q_1,\qquad m_2n\equiv a\bmod q_2.
\end{equation}
Here $q_i\sim Q$, $(q_1q_2,a)=1$, $p,\ell\sim L$ are
primes, $(p\ell,n)=1$ and $n\sim N$, $m,m_2\sim M$.
The scale to save against is $W_0=Y^2 L^2 S^2$.
Put $U=\max(1,S/T)$ and $V=\max(1,T/S)$, so $TU=SV$.
For given $n,q_i$ each of $m,m_2$ has $O(U)$ choices.

The terms $q_1p=q_2\ell$ cost $\les NQL U^2$, by counting
factorizations. Otherwise count $n$ by the divisors of the
difference. Thus $p=\ell$ or $(q_1q_2,p\ell)>1$ costs
$\les Q^2 L U^2$. Both errors divided by $W_0$ are
$\les E^2/L$. In the remaining terms, write
\[
   q_1=gs,\qquad q_2=gt,\qquad(s,t)=1,\qquad
           sp-t\ell=rn,\qquad 0<|r|\ll LST/g .
\]
Indeed $(n,gst)=1$ and $(rn,stp\ell)=1$ by the exclusions.
Split into dyadic ranges
\begin{equation}\label{eq:bin}
      g\sim G,\quad |r|\sim R,\quad (m,r)\sim H,\qquad
                       R=LST/(G B),
\end{equation}
where $G,B,H\gg1$ and there are only logarithmically many
choices in each variable.

Let $\mathcal N$ be the number of terms in a part. We have
\begin{equation}\label{eq:firstcount}
     \mathcal N\les Y^2 L R U/H=W_0 V/(GBH).
\end{equation}
Fix $m,n$ and count $gs$ and $g$ by divisors of $mn-a\ne0$.
A divisor of $m$ of size $H$ must divide $r$, leaving
$\les R/H$ choices. For fixed $\ell$, the congruence
$sp\equiv rn\bmod\ell$ allows $O(1)$ primes $p$, since
$(s,\ell)=1$. This gives $t$ and leaves $O(U)$ choices
of $m_2$. Fix $\epsilon>0$ with $2\rho+10\epsilon<1$.
By \eqref{eq:firstcount} we can restrict to
\begin{equation}\label{eq:binbound}
                    GBH\le V L^\epsilon .
\end{equation}

\subsect{The second square}
Use the unique solution $u,v$ of $su-tv=a$ with $1\le u\le t$.
Then there are integers $j,k$ with
\begin{equation}\label{eq:jk}
                  \ell m=js+rv,\qquad p m_2=kt+ru .
\end{equation}
For instance $rn\equiv-t\ell\bmod s$ and
$tv\equiv-a\bmod s$ give $rv\equiv \ell m\bmod s$.
The analogous computation modulo $t$ gives the other
equality. The lifts to the full moduli are exactly
\begin{equation}\label{eq:lift}
       g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn .
\end{equation}
Multiplication of the expressions on the right by $s,t$
respectively gives $\ell(mn-a),p(m_2n-a)$.

In the sum $\cW_1$ for the part \eqref{eq:bin}, keep
$g,s,t,\ell$ outside the square, so the two $\gamma$
weights drop out by Cauchy's inequality. With
$z=(p,r,j,k)$ we get
\begin{equation}\label{eq:second}
  |\cW_1|^2\ll (Q^2 L/G)\cV,\qquad
  \cV=\sum_{g,s,t,\ell}
             \abs{\sum_z F(m)\ov{F(m_2)}}^2 .
\end{equation}
All preceding tests are imposed in the sums, with
$n=(sp-t\ell)/r$. The comparison scale is
\[
                 V_0=\frac{W_0^2G}{Q^2L}
                     =Y^2L^3 S^4G/T^2 .
\]
Use primes on letters for the second copy. Thus $p'$ is
a second amplifying prime, and the same $s,t,u,v,\ell$
occur. Define
\[
        J=LGS/T,\qquad L^{1-2\epsilon}\le R\ll L^2,\qquad
                      L^{1/2+3\epsilon}\le J\ll L^2 .
\]
These bounds and $H=o(J)$ follow from \eqref{eq:binbound}
and \eqref{eq:size}. For example
$R\gg L^{1-\epsilon}ST/V$ and $J\ll L^{1+\epsilon}U$.
Partition $v/s\in[-2,2]$ into $O(1+R/J)$ intervals of
length comparable to $\min(1,J/R)$. For given $r,r'$ and
one such interval, each of $j,k,j',k'$ is in a fixed
interval of length $O(J)$, since
\begin{equation}\label{eq:jkbox}
           j=-rv/s+O(J),\quad k=-ru/t+O(J),\quad
                                  u/t=v/s+a/(st).
\end{equation}
We use this partition only to count possibilities.

\begin{lem}\label{lem:bezout}
Fix $s\asymp Q/G$ with $(s,a)=1$.
If $D\le L^{12}$, $(D,s)=1$, and $L^{-3}\le\Delta\ll1$,
the number of solutions of
\[
      tv\equiv-a\bmod s,\qquad t\equiv t_0\bmod D,\qquad
                                    v\equiv v_0\bmod D
\]
with $t,v$ in intervals of lengths $O(s),\Delta s$
respectively is $\ll_a\Delta s/D^2$.
\end{lem}

\begin{proof}
Complete both progressions modulo $s$. The pair of zero
frequencies gives $O(\Delta s/D^2)$. For the others use
the Weil bound for Kloosterman sums
\cite[Corollary~11.12]{IK}. With frequencies multiplied by
$D$ and centred to $b,c$, the normalized Fourier coefficients
are $O(1/(1+|b|)),O(1/(1+|c|))$ by geometric summation.
The common divisor with $s$ is unchanged. For $h\mid s$ the
product of the two bounds summed over $h\mid b,c$ excluding
$(0,0)$ is $O(\log^2(2s)/h)$. Summing with weights $\sqrt h$
shows that the error is $s^{1/2+o(1)}$. This is absorbed
since $s\gg YL^{-2}$.
\end{proof}

\subsect{The first count with congruences}
We now have
\begin{equation}\label{eq:secondcount}
      \mathcal N\les (Q^2/G)L^2 (J/L)^2/H=W_0 G/H.
\end{equation}
Fix $g,s,p,\ell,r$ and one of the $\les1$ divisors $h\sim H$
of $r$ that must divide $m$. Then $h\mid j$ by
\eqref{eq:jk}. Apply Lemma~\ref{lem:bezout} with
$D=|r|p\ell$, taking $\Delta$ to be the length of an
interval in \eqref{eq:jkbox}. Thus we can count as for
uniform independent residues of $t,v$ modulo $D$, at cost
$O(\Delta s)$. The condition on $t$ modulo $|r|$ has
density $1/|r|$. Given $t$ modulo $p\ell$ with $(t,p\ell)=1$,
the tests
\[
         j\equiv-rv\bar s\bmod\ell,\qquad
               k\equiv-ru\bar t\bmod p
\]
prescribe independent residues of $v$ since $u=(a+tv)/s$.
There are $O(J/H)$ possible $j$ and $O(J)$ possible $k$,
at cost $1/(p\ell)$ per pair. Sum over the intervals in
\eqref{eq:jkbox} using their lengths, then over $r$ with
weight $1/|r|$. This gives \eqref{eq:secondcount}.

\subsect{Terms omitted from the second square}
Put
\begin{equation}\label{eq:minor}
         d=(jr'-j'r)/\ell=(r'm-rm')/s .
\end{equation}
This is an integer because $(s,\ell)=1$.
For $d=0$ and the first copy fixed, $r'$ is in a single
class modulo $|r|/(m,r)$, leaving $O(H)$ choices.
Now $m'$ is known. The first congruence for $m'n'$ has
$O(1+N/Q)\les1$ possible $n'$ since $(m',gs)=1$.
This gives $p'$, leaving $O(U)$ choices of $m_2'$.
If $rk'=r'k$ then $rp'm_2'=r'pm_2$ and $p'\mid p m_2$
since $(p',r')=1$. This gives $\les1$ choices of $p'$.
The same bound holds for $p'=p$ or $p'\mid r$, and we
can exchange copies for $p\mid r'$. For each $p'$ the
integer $n'$ divides $sp'-t\ell\ne0$, leaving $\les U^2$
terms. By \eqref{eq:secondcount}, the total cost of these
omissions divided by $V_0$ is
\[
    \les \frac{\mathcal N(HU+U^2)}{V_0}
          \les \frac{(T/S)^2(U+U^2/H)}L\les E^2/L .
\]
Denote the remaining sum by $\cV_*$, and its number of
terms by $\cV^\#$. The primes $p,p',\ell$ are distinct
and coprime to $g r r'$.
\begin{lem}\label{lem:twocount}
With the above notation, $\cV^\#\les V_0 G$.
\end{lem}

\begin{proof}
The two first coefficients $j,j'$ now use the same residue
of $v$ modulo $\ell$. They satisfy
$j'\equiv\alpha j\bmod\ell$ for $\alpha=r'\bar r\bmod\ell$.
Let $\lambda(\alpha)$ be the shortest nonzero length in
this lattice of determinant $\ell$. In intervals of length
$O(J)$ the number of such pairs is
\begin{equation}\label{eq:lattice}
                       \ll 1+J^2/L+J/\lambda(\alpha).
\end{equation}
Indeed, count the lines parallel to a shortest vector,
of spacing $\ell/\lambda(\alpha)$, and then the points on
each. Here $\lambda(\alpha)\ll\sqrt L$ by the pigeonhole
principle. Moreover,
\[
                 \sum_{\alpha\bmod\ell}1/\lambda(\alpha)\ll\sqrt L .
\]
For $1\le Z\ll\sqrt L$ there are only $O(Z^2)$ slopes
with length at most $Z$, since each short vector determines
the slope. Sum over dyadic $Z$.

The two tests on $t$ modulo $|r|,|r'|$ require
$(r,r')\mid p-p'$ and then have density $(r,r')/|rr'|$.
For these pairs we have
\begin{equation}\label{eq:slope}
  \sum_{r,r'}\frac{(r,r')}{R^2}\les1,\qquad
  \sum_{r,r'}\frac{(r,r')}{R^2\lambda(r'\bar r)}
             \les L^{-1/2}+\sqrt L/R\les L^{-1/2+2\epsilon}.
\end{equation}
The first estimate follows by summing common divisors.
For the second, majorize the greatest common divisor by
the sum of the $c$ dividing $r,r'$ and $p-p'\ne0$.
For fixed slope the number of pairs with $c\mid r,r'$
is $O((R/c)(1+R/(c\ell)))$ since $(c,\ell)=1$.
Sum over the slopes and the divisors of $p-p'$.
Thus \eqref{eq:lattice} summed with the density on $t$
costs $\les J^2/L$, since $J\ge L^{1/2+3\epsilon}$.

For fixed $s$ write $g=g_0g_1$, where $g_0$ is the part
supported on primes dividing $s$. Apply Lemma~\ref{lem:bezout}
with
\[
                        D=\ell p p'\lcm(|r|,|r'|)g_1.
\]
We have $(D,s)=1$ and $D\le L^{12}$. Given $t,v$ modulo
$\lcm(|r|,|r'|)g_1$, the values of $n,n'$ and $u$ are known
modulo $g_1$. The product in this modulus allows the divisions
by $r,r'$ even if they share primes with $g_1$.
Since $(nn',g_1)=1$, the lifts \eqref{eq:lift} determine
$k,k'$ modulo $g_1$. Each now has $O(J/g_1)$ choices
because $J/g_1\gg LS/T\gg1$.

After specifying $t$ modulo $\ell p p'$, the corresponding
residues of $v$ remain free. The two tests on $j,j'$ cost
$1/\ell$ for each compatible pair above. Those on $k,k'$
cost $1/(pp')$ per pair. Using \eqref{eq:slope} and summing
the lengths of the intervals in \eqref{eq:jkbox}, we obtain
a bound $\les s(J/L)^4 g_1^{-2}$ for each $s,g,\ell,p,p'$.
Finally
\[
 \sum_{g\sim G}g_1^{-2}\le
       \sum_{\substack{g_0\le 2G\\ b\mid g_0,\ b\ {\rm prime}
                                 \ \Rightarrow\ b\mid s}}1
                    \sum_{g_1\ge1}g_1^{-2}\les1 .
\]
For any fixed $\tau>0$ the first sum is at most
$(2G)^\tau\prod_{b\mid s,\ b\ {\rm prime}}(1-b^{-\tau})^{-1}$,
and $\omega(s)=o(\log Y)$. There are $O(Q/G)$ choices
of $s$ across the dyad in $g$. The bound for $\cV^\#$
is therefore $\les(Q/G)^2L^3(J/L)^4=V_0G$.
\end{proof}

\section{The minor in Cauchy's inequality}\label{sec:directions}

The remaining sum $\cV_*$ in Section~\ref{sec:squares}
contains four arguments $m,m',m_2,m'_2$. To retain the last
two as linear forms on a common column, put
\[
        b=jt+ru,\quad b'=j't+r'u,\qquad
                  X=(m,m')^t,\quad Z=(b,b')^t .
\]
Here $X$ denotes a column only in this section.
Equation \eqref{eq:jk} gives
\[
          sb=t\ell m+ar,\qquad sb'=t\ell m'+ar',\qquad
                  \det(X,Z)=ad .
\]
Thus $b,b'\asymp LM$ and $0<|d|\ll LS^2$ by
\eqref{eq:minor}. Write
$\pi=(g,\ell,p,p',r,r',j,j',k,k')$ for the remaining data.
Once $X,Z,\pi$ are given, one recovers
\begin{equation}\label{eq:recover}
 \begin{aligned}
   s&=(r'm-rm')/d,            &v&=(jm'-j'm)/d,\\
   t&=(r'b-rb')/(\ell d),     &u&=(jb'-j'b)/(\ell d).
 \end{aligned}
\end{equation}
The forms giving $m_2,m_2'$ are
\[
       \lambda_{\pi,1}(Z)=\frac{b+(k-j)t}{p},\qquad
       \lambda_{\pi,2}(Z)=\frac{b'+(k'-j')t}{p'}.
\]
With denominators $p\ell d,p'\ell d$ their numerator rows are
\begin{equation}\label{eq:rows}
          (kr'-rj',r(j-k)),\qquad ((k'-j')r',jr'-k'r).
\end{equation}
Their determinant is $\ell d(kr'-k'r)\ne0$.

\subsect{The third square}
For fixed $X,d$ the possible $Z$ are spaced by the
primitive vector $X/(m,m')$, so there are $O(L(m,m'))$
in the box. Summing the greatest common divisor over $X$
costs $\les M^2$. Therefore
\[
                    \sum_{X,Z,\ d\ne0}\frac1{|d|}\les M^2L
\]
on the indicated ranges with $\det(X,Z)=ad$. Applying
Cauchy's inequality with this reciprocal gives
\begin{align}
  |\cV_*|^2&\les M^2L\,\cA,\notag\\
   \cA&=\sum_{X,Z}|d|
       \abs{\sum_{\pi\ \mathrm{admissible}}
                  \ov{F(\lambda_{\pi,1}(Z))}
                       F(\lambda_{\pi,2}(Z))}^2.                       \label{eq:third}
\end{align}
The functions on $m,m'$ have dropped out. We have kept
every nonzero minor. Our new scale is
\begin{equation}\label{eq:A}
                    A_0=V_0^2/(M^2L)=Y^2 L^5 S^6 G^2/T^4 .
\end{equation}

\begin{lem}\label{lem:repeat}
For fixed $X,Z$ and two prescribed ordered directions of
\eqref{eq:rows}, there are $\les1$ admissible choices of $\pi$.
\end{lem}

\begin{proof}
For the first direction write
\[
 (kr'-rj',r(j-k))=h(A,C),\qquad
                      p\ell d m_2=h(Ab+Cb')\ne0 ,
\]
where $(A,C)$ is a primitive integer row. We need only
consider directions arising from the data, so its entries
are polynomially bounded. If $p\mid h$ then $p\mid j-k$
because $(r,p)=1$, hence $p\mid b$. Thus $p$ divides
$b(Ab+Cb')\ne0$ and has $\les1$ choices.
Also $s(pm-b)=r(mn-a)$, $(s,r)=1$ and $pm\ne b$ since
$mn\asymp Y^2$ and $a$ is fixed. It follows that
$r\mid pm-b$, giving $\les1$ choices. The second direction,
by the same argument with the copies interchanged and
the two entries of the direction exchanged, gives
$\les1$ choices of $p',r'$.

Next $\ell\mid r'b-rb'=\ell d t\ne0$. Now $s,t$ are
known, $n=(sp-t\ell)/r$ and $g\mid mn-a$.
This gives $\les1$ choices of $g$. We know $u,v,j,j'$.
The prescribed first direction fixes $k$ since
\[
                   k(Cr'+Ar)=r(Aj+Cj').
\]
If $Cr'+Ar=0$, a solution would have $Aj+Cj'=0$,
contradicting $jr'-j'r\ne0$. The other direction fixes
$k'$ in the same way.
\end{proof}

One direction alone leaves the other coefficient free,
the point of Li's correction \cite[Lemma~4.3]{LiFixed}.
In \eqref{eq:third} two copies $\pi,\wt\pi$ with the
same pair of directions in either order therefore cost
$\les LS^2\cV^\#$. By Lemma~\ref{lem:twocount} this is
\[
                  \les L S^2 V_0 G = A_0 T^2/L .
\]
The remaining terms have three or four directions and
can be treated together.

\begin{prop}[Sum over a determinant]\label{prop:det}
Assume $L=Y^{1/24000}$, $M=YS$, $1\ll S\ll L^{1/2}$,
$p_0\asymp M$ prime, $1\le |D|\ll L^2$ and $1\le m\le L^{18}$.
Let $\Omega$ be the intersection of a bounded number of
half-spaces in $\R^4$, open or closed on each face, with
integral normals of sup norm at most $L^4$. On $\Omega$
assume $\norm v\asymp LM$, $\norm w\ll M$ for the two
columns $v,w$. Let $W$ have period $m$ in the four variables
and sum of absolute normalized Fourier coefficients $\les1$.
Let $\lambda_i$, $1\le i\le4$, be nonzero rational linear
forms in two variables, each with a common denominator for
its two coefficients, with numerators and denominator of
modulus at most $L^4$. Assume the first two have distinct
directions, each different from both remaining directions.
For one-bounded functions $F_i$ supported on the integers in
$(-p_0/2,p_0/2)$ take the value zero at noninteger arguments.
Assume $F_1,F_2$ have $U^3(\F_{p_0})$ norm at most $Y^{-1/2200}$.
Then
\begin{equation}\label{eq:det}
 \abs{\sum_{\substack{v,w\in\Z^2,\ (v,w)\in\Omega\\\det(v,w)=D}}
                W(v,w)\prod_{i=1}^4 F_i(\lambda_i(v))}
                                      \les Y^2 L^{-35/2}.
\end{equation}
\end{prop}

We prove the proposition in Sections~\ref{sec:fibre}--\ref{sec:constant}.
Here we give the complete passage to Proposition~\ref{prop:raw}.

\subsect{Counting the parameters in the two copies}
First count $g,p,p',r,r'$ for $\pi$. Use the intervals
in \eqref{eq:jkbox} to count $j,k,j',k'$.
Then $\ell$ is a divisor of $jr'-j'r\ne0$ and $d$ is
determined. This gives
$\les G L^2 R^2 J^4 (1+R/J)$ possibilities.
For $\wt\pi$, the same $d$ must occur. Count $g,\ell,p,p'$,
the interval and $k,k'$ for this copy. For fixed $r,r'$
the line $jr'-j'r=\ell d$ gives $O(1+J(r,r')/R)$ choices
of $j,j'$. Summing the greatest common divisor gives
$\les G L^3 J^2(R^2+JR)(1+R/J)$ possibilities.
Thus the pair count is
\begin{equation}\label{eq:pairs}
             \les G^2 L^5 R^3 J^4(R+J)^3
                    \les G^2 L^{15} S^{10}(T^2+L^{4\epsilon}).
\end{equation}
Indeed, write $R=LSu_0$, $J=LSv_0$ with $u_0=T/(GB)$,
$v_0=G/T$. Then $u_0v_0\ll1$, $u_0\ll T$ and
$v_0\les L^\epsilon$ by \eqref{eq:binbound}. Use
$u_0^3v_0^4(u_0+v_0)^3\ll u_0^2+v_0^4$.
No restriction to an interval of $v/s$ has to be retained
once the data are counted.

\subsect{Recovering the original tests}
For fixed parameters in both copies apply
Proposition~\ref{prop:det} to $(Z,X)$ with $D=-ad$.
We spell out the congruence conditions. Write
\[
      s=S_1/d,\quad v=V_1/d,\quad t=T_1/(\ell d),
               \quad u=U_1/(\ell d)
\]
using \eqref{eq:recover}. Require these four numbers to be
integral. The determinant gives $su-tv=a$, and $(gst,a)=1$
implies $(s,t)=1$. Impose $(gst,p p'\ell)=1$.
Then $rn=sp-t\ell$, with
$n=(pS_1-T_1)/(dr)$ required integral, implies
$(rn,stp\ell)=1$. The same holds for the second prime.
The identities \eqref{eq:jk} are recovered by inversion.
Require both remaining arguments to be integral and impose
\eqref{eq:lift} and its primed version. This gives
\eqref{eq:first}, including $(n,g)=1$, and likewise for $n'$.

All these congruences, including the two tests on $(m,r)$
and $(m',r')$ in \eqref{eq:bin}, use a modulus dividing
\[
                        |a g\ell^2 d r r' p p'| .
\]
For example the two tests of \eqref{eq:lift} can use
$|g\ell^2 dr|$ and $|gp\ell dr|$, and testing $t$ against
$\ell$ uses $\ell^2|d|$. A condition on a greatest common
divisor with a fixed integer is a sum of $\les1$ linear
congruence tests by divisor enumeration and M\"obius inversion.
Each linear congruence has Fourier mass at most one by
orthogonality. In a common multiple for the two sets of data
count $d$ once. The period is at most
\[
         O_a(G^2 L^8 R^4 |d|)\ll_a L^{13} S^6 T^4/(G^2B^4)
                                     \le L^{18}
\]
for large $Y$ by $\rho<1/2$.
The size tests on $m_2,m'_2$ already follow from the
supports of their weights. The remaining size conditions,
including $1\le u\le t$, are linear inequalities with
integer normals of size $O(L(R+J))$ or smaller. The rows \eqref{eq:rows} have
size $O(R(R+J))$, with denominators $O(L^3S^2)$.
Since $R\ll LST$, $RJ\ll L^2S^2$, these bounds are
below $L^4$ for large $Y$. We may impose the indicated
boxes for both columns explicitly.

Finally \eqref{eq:small} applies to any two functions on
unrepeated directions, with or without conjugation.
Using \eqref{eq:det} for each pair in \eqref{eq:pairs}
and including the weight $|d|\ll LS^2$ in \eqref{eq:third},
the ratio to $A_0$ in \eqref{eq:A} is
\[
          \les L^{11-35/2}S^6 T^4(T^2+L^{4\epsilon})
                          \les L^{-1/2}
\]
since $12\rho+4\epsilon<6$.
Together with the fully repeated pairs and the earlier
omissions this saves a fixed power in each of the three
squares, since $E^2/L=L^{2\rho-1}$. This proves
Proposition~\ref{prop:raw} subject to Proposition~\ref{prop:det}.
\hfill$\square$

\section{Fourier expansion along the second column}\label{sec:fibre}

We prove Proposition~\ref{prop:det}. We use the expansion
of the complementary column as in
\cite[\S3]{Complements} and \cite[\S\S2--5]{Zhou}.
For example, if $v=(q,n)^t$ is primitive and $D=-1$,
then $w_1/q=\bar n/q\bmod1$. The parallel coordinate of
$w$ determines which translate of this inverse meets the
region. We need to resolve the translate while keeping the
weights on $v$ and a possibly long period on both columns.

The Fourier mass hypothesis permits us to consider just
\[
                      W(v,w)=e_m(A\cdot v+B\cdot w)
\]
for fixed integer vectors $A,B$. Suppose for a moment that
$v$ is primitive and that we have chosen one complement.
The others are obtained by adding $jv$ to it. In particular
the extra periodic factor is $e_m(jB\cdot v)$. Expansion on
a progression of step $m$ in the parallel coordinate will
therefore select just the frequencies $h\equiv-B\cdot v\bmod m$.
This selection is useful if the bound for a single frequency
retains the proportion of allowed $v$. We establish that
dependence in Section~\ref{sec:changes}.

\subsect{Smoothing in the original coordinates}
We first bound the number of points of determinant $D$
in a box of radius $O(LM)$ on a fixed integer level of a
nonzero integral linear form of height at most $L^4$.
After permutations write the determinant equation as
$x_1x_4-x_2x_3=\pm D$ and the level as
$\sum_i b_i x_i=l$ with $b_1\ne0$. Elimination gives
\[
    (b_1 x_2+b_3 x_4)(b_1 x_3+b_2 x_4)
         =b_1 l x_4-(b_1 b_4-b_2 b_3)x_4^2\mp b_1^2 D .
\]
When the right side is nonzero fix $x_4$ and count its
factorizations by the divisor bound. When it vanishes,
$x_4\mid b_1^2D$ and one of $x_2,x_3$ is determined.
The other has $O(LM)$ choices in its original interval.
Thus the bound in both cases is $\les LM$.

Include explicit boxes and split into a bounded number
of regions in which a signed coordinate of $v$ is
$\gg LM$. Smooth each threshold by convolution with
a fixed smooth probability density scaled to radius
$\Delta=Y L^{-21}$ in the value of its linear form.
We can omit tests with zero normal after evaluating them.
The level bound just proved shows that this change costs
\begin{equation}\label{eq:boundary}
                   \les (1+\Delta) LM\ll Y^2 L^{-39/2}.
\end{equation}
Write $W_\infty$ for the resulting smooth weight.
Its support still satisfies $\norm v\asymp LM$,
$\norm w\ll M$.

\subsect{The progression of complements}
Fix the content $c$ of $v$, which divides $|D|$. Put
\[
               v=c x,\qquad D_0=D/c,\qquad R=LM/c .
\]
Then $x$ is primitive, $\norm x\asymp R$ and
$YL^{-1}\ll R\ll YL^{3/2}$. Write $x^\perp=(-x_2,x_1)^t$.
For each unimodular class $a\bmod m$ of $x$ choose $b(a)$
with $\det(a,b(a))=D_0\bmod m$. Here unimodular means
$(a_1,a_2,m)=1$. All compatible classes are $b(a)+ja$
for a unique $j\bmod m$, by B\'ezout. Hence there exists
a complement of $x$ in class $b(a)$, and
\[
           w=t x+D_0 x^\perp/\norm x^2,\qquad
                   t\in\theta(x)+\Z ,
\]
where $t\equiv\theta(x)\bmod m$ designates that class.
Replace $w$ by $t x$ in $W_\infty$ alone. The pointwise
loss is $O(L^4 |D_0|/(R\Delta))$, on at most
$O(R^2(1+M/R))$ points. This is negligible in \eqref{eq:det}.

Put
\[
 I_h(x)=\int_\R W_\infty(c x,t x)e(-ht/m)\dd t,\qquad
 \mathcal F(x)=\prod_i F_i(c\lambda_i(x)).
\]
Poisson summation on the progressions $\theta(x)+j+m\Z$
and the sum over $j\bmod m$ give the expression
\begin{equation}\label{eq:fibre}
      \sum_{h\in\Z}\sum_{x\ \mathrm{primitive}}
           A_h(x)\mathcal F(x) I_h(x)e(h\theta(x)/m),
\end{equation}
where $A_h$ has period $m$ and
\[
       A_h(a)=\ind_{h+B\cdot a=0\bmod m}
                  e_m(cA\cdot a+B\cdot b(a))
\]
on unimodular classes and is zero otherwise.
In particular the sum on $j$ has absorbed the factor $1/m$
of Poisson summation.

\subsect{Bounds uniform in the frequency}
Write $x=Ry$, $t=(M/R)z$. On the fixed compact support,
derivatives of total order $j$ of $W_\infty(cRy,Mzy)$ are
$O_j(L^{27j})$ since $L^4 LM/\Delta\ll L^{27}$.
For $h\ne0$ write
\[
                b_h=\min(M/R,m/|h|),\qquad
                \Psi_h(y)=I_h(Ry)/b_h.
\]
We have
\begin{equation}\label{eq:smoothmode}
           |\Psi_h|\ll1,\qquad
           |\partial^\alpha\Psi_h|\ll_\alpha L^{54|\alpha|}
                   \quad (|\alpha|\ge1).
\end{equation}
For the supremum bound each smoothed test has bounded
variation as a function of $z$, uniformly in $y$, by
monotonicity. For the derivatives use at most one integration
by parts, at cost $L^{27(|\alpha|+1)}$.
We may also truncate $|h|$ at $mL^{32}$ with total error
$O_A(Y^{-A})$ for each fixed $A$. Beyond that point
$|h|M/(Rm)\ge L^{31}$ so repeated integration by parts
gives the claim.

The estimate we need for a nonzero frequency is as follows.
Let $P\asymp Y^{0.48}$ be prime, and let $\Psi_*$ be a
smooth function on a fixed annulus satisfying the bounds
\eqref{eq:smoothmode}. For any one-bounded weight $A_*$ of
$x\bmod m$, taken zero off unimodular classes, we claim
that for $1\le |h|\le m L^{32}$,
\begin{align}
  &\abs{\sum_{x\ \mathrm{primitive}}
     A_*(x)\mathcal F(x)\Psi_*(x/R)e(h\theta(x)/m)}\notag\\
  &\qquad\les
       R^2P^{-1/512}\frac{1}{m^2}\sum_{a\bmod m}|A_*(a)|
                        + R^2 P^{-1/2}+|hD_0|.                       \label{eq:mode}
\end{align}
The sum on $a$ is over two coordinates. For each such $a$,
\[
     \sum_{1\le |h|\le m L^{32}} b_h |A_h(a)|
                         \ll M/R+\log Y ,
\]
by the single class of frequencies in \eqref{eq:fibre}.
Consequently \eqref{eq:mode} bounds the main contribution
of nonzero modes by
\[
          \les R^2 (1+M/R)P^{-1/512}\ll Y^2 L^{3-22.5}.
\]
The two errors in \eqref{eq:mode} are negligible even
summed trivially with $b_h\ll L$ over $|h|\le L^{50}$.
We next prove \eqref{eq:mode}.

\section{Nonzero frequencies, one residue class at a time}\label{sec:changes}

We use the changes of basis associated to lines modulo a prime
in Thrubwell \cite[\S4.1]{Thrubwell}, Li
\cite[Lemma~5.1]{LiFixed} and Zhou \cite[\S3]{Zhou}.
We give the local calculation to keep track of the residue
weights in \eqref{eq:mode}. In particular we will take a
square root separately for each input line and residue.

\subsect{Counting the changes}
Use the family $\cG$ of \cite[Lemma~3.1]{Zhou}, consisting of
$g\in\mathrm{SL}_2(\mathbb Q)$ with $Pg$ integral, $g$
nonintegral and $\norm g,\norm{g^{-1}}\le30$ in Euclidean
operator norm. It is closed under inversion.
The input line $\cL_g$ is the kernel of $Pg$ modulo $P$,
and the output line is $\cL_{g^{-1}}$, the image of $Pg$
modulo $P$. Indeed $Pg$ has rank one modulo $P$ and its
adjugate is $Pg^{-1}$. For a line $\cL$ let
$\Gamma=\{x\in\Z^2:x\bmod P\in\cL\}$.
For $g$ with this input line,
\[
       \Gamma=\Z^2\cap g^{-1}\Z^2,\qquad
             \Gamma\subset g^{-1}\Z^2\subset P^{-1}\Gamma .
\]
The last inclusion follows by multiplying by $P$ and
testing integrality of both input and output.

There are $\asymp P$ matrices for each input line.
Indeed each intermediate lattice of covolume one
corresponds to a line in $P^{-1}\Gamma/\Gamma$.
Two matrices giving the same lattice differ on the left
by an integral matrix of bounded norm. For the lower bound
discard $\Z^2$ and the lattices having a nonzero vector
$b/P$ of length below $1/10$. Each such $b\in\Gamma$
determines the lattice, and one coordinate of $b$ determines
the other by its residue and size. Thus at most $P/5+1$
lattices are lost to short vectors. On each remaining
lattice take a shortest nonzero vector and complete it to
an oriented basis, reducing the second vector along the
first. The first has length in $[1/10,2]$ by Minkowski's
theorem and the other has squared length at most $101$.
The basis matrix is a possible $g^{-1}$, since both it
and its inverse have denominator dividing $P$ and the
intersection with $\Z^2$ is $\Gamma$. Finally for any
$x\bmod P$ nonzero on the input line, $gx=0\bmod P$
requires the lattice generated by $\Gamma$ and $x/P$.
Thus only $O(1)$ matrices give this exclusion.

\subsect{The change of the parallel coordinate}
For each input line choose an integral basis $(e,f)$ with
$\det(e,f)=1$ and $e$ spanning the line modulo $P$. For
example take $e=(1,z)^t$, $f=(0,1)^t$ on a nonvertical
line. Write
\[
          x=t e+Pu f\in\Gamma,\qquad B_g=Pg f .
\]
Modulo $P$, $B_g$ is nonzero and $ge=r_g B_g$ for some
$r_g\in\F_P$ since $\det(ge,B_g)=P$. Thus
\[
                gx=X_g(x) B_g\bmod P,\qquad X_g=u+r_g t .
\]
The kernel of $X_g$ on $\Gamma/P\Gamma$ is
$P g^{-1}\Z^2/P\Gamma$. For distinct intermediate lattices
the two coordinates $X_g,X_{g'}$ are independent.

Let $x$ be primitive with $tX_g(x)\ne0\bmod P$. Then $gx$
is primitive since $Pg^{-1}$ is integral. Take $w$ with
$\det(x,w)=D_0$ in the base class for $x$. To make
$gw+(z_g/P)gx$ integral and in the base class for $gx$
we need
\begin{equation}\label{eq:zg}
      z_g\equiv -D_0/(tX_g(x))\bmod P,\qquad
                       z_g\equiv j_g(x\bmod m)\bmod m .
\end{equation}
For the first test use $w=A e+B f$, so $tB=D_0\bmod P$
and $Pg w=B B_g\bmod P$. The second test is the unique
translation of the complementary class modulo $m$.
Here $g$ acts invertibly since $P>m$.
The perpendicular component of $w$ has length
$|D_0|/\norm x$. The change it makes in the parallel
coefficient after applying $g$ is $O(|D_0|/R^2)$
on our support. Consequently
\[
        \theta(gx)=\theta(x)+z_g/P+O(|D_0|/R^2)\pmod m .
\]

\subsect{A square for each input class}
Call a line good if none of the primitive integral rows
of the four forms vanishes on it modulo $P$.
The row lengths are $O(L^4)$, so there are at most four
exceptional lines. Removing outputs on them costs
$O(R^2/P)$ by counting in a box modulo $P$.
For each remaining primitive output $y$ average over
$g^{-1}$ with input line spanned by $y\bmod P$.
Discard $g^{-1}y=0\bmod P$ at cost $O(R^2/P)$ by the
count above. Thus we may sum over primitive inputs $x$,
with $\cL_g$ their line, $gx$ on a good line and
$X_g(x)\ne0$, weighting each $g$ by the reciprocal
of the number of matrices with input line $\cL_{g^{-1}}$.
This weight is $O(1/P)$ and depends only on $g$.
The total phase error in \eqref{eq:mode} is $O(|hD_0|)$.

Fix $\cL_g=\cL$ and the input residue $x\equiv a\bmod m$.
The number of possible inputs in our box is
$O(N_*)$, where $N_*=R^2/(Pm^2)$, by counting modulo $Pm$.
The common phase $e(h\theta(x)/m)$ can be removed by
Cauchy's inequality on these inputs. By \eqref{eq:zg}
and the Chinese remainder theorem the part of the change
of phase modulo $m$ is constant for each $g$.
The absolute value of each matrix coefficient is
$O(|A_*(ga)|/P)$. In the second moment drop the
primitivity restriction by nonnegativity, retaining
$t\ne0\bmod P$ and the tests on $X_g$.

Pairs with equal intermediate lattice cost $O(N_*/P)$ in
this second moment by their bounded multiplicity.
Otherwise the phase in the pair is
\begin{equation}\label{eq:kernel}
        K(X_g,X_{g'})=e_P(C/(X_g X_{g'})),\qquad
                  C=h\bar m D_0(r_g-r_{g'})\ne0\bmod P,
\end{equation}
extended by zero on the axes. Indeed the difference of the
two residues in \eqref{eq:zg} cancels $t$, and
$|hD_0|\ll L^{52}<P$. We can now add the inputs with
$t=0\bmod P$ at cost $O(N_*/P)$ per pair before the
matrix coefficients, since these inputs lie in $P\Z^2$.

We show below that the sum for each such pair, before
the coefficients, is $\les N_* P^{-1/256}$.
On taking the square root in Cauchy's inequality the cost
for this input line and residue is then
\[
   \les N_* P^{-1/2}
        +N_* P^{-1/512}\frac{1}{P}
                   \sum_{g:\cL_g=\cL}|A_*(ga)|.
\]
Summing first over $a$ uses only that $g$ permutes the
classes modulo $m$. Summing over the lines now gives
\eqref{eq:mode}.

\subsect{Eight differences with smooth shifts}
We prove the pair estimate, using the phase calculation
in Zhou \cite[Lemmas~4.1 and 4.2]{Zhou}.
Normalize the measure on $x\in\Gamma$, $x\equiv a\bmod m$
by $1/N_*$. Besides \eqref{eq:kernel} there is a smooth
weight from $\Psi_*(gx/R)\ov{\Psi_*(g'x/R)}$ and eight
one-bounded factors, one for each of the four forms
at each of $gx,g'x$.

For a factor at $gx$ let $q_i$ be a primitive integral
vector in the kernel of the output form.
Take the step $d_i=mP g^{-1}q_i\in m\Gamma$.
It has length $O(mP L^4)$. On $\Gamma/P\Gamma$ it has
$X_g(d_i)=0$ and $X_{g'}(d_i)\ne0$. Indeed
$g^{-1}q_i$ is nonintegral since $q_i$ is off the good
output line, so $d_i\notin P\Gamma$. For the other four
factors exchange $g,g'$. Within either group the directions
may repeat.

Take $J_*=P Y^{1/100}$ and let $z_i,z_i'$ be independent
integers with weights proportional to $\phi(z/J_*)$, with
$\phi$ a fixed nonnegative smooth function of compact
support and positive integral. We have
\[
      mP^2 L^8Y^{1/100}\ll RY^{-1/40},\quad
      mP^2\ll RY^{-1/40},\qquad L^{54}=Y^{0.00225}.
\]
All translated supports are therefore in a box of normalized
mass $O(1)$. At step $i$ average a translation by $z_i d_i$,
factor out all copies of the chosen function since they are
invariant, and apply Cauchy's inequality in $x$ and all
previous step variables. Expand the new square and translate
back. This replaces the remaining product by its multiplicative
difference at $(z_i'-z_i)d_i$. After eight steps the
$256$th power of the normalized sum is bounded by a constant
times the absolute value of the average of these differences
of the kernel times the $256$ translated smooth weights.

Keep these weights when completing the sum. In variables
scaled by $R$ and $J_*$, the smooth product, including the
shift cutoffs, has derivatives of order $j$ bounded by
$O_j(L^{54j})$ by \eqref{eq:smoothmode}. The periodic
factor, including the lattice and class indicators, has
period $mP^2$ in each coordinate of $x$ and $P$ in each
of the sixteen shift variables. Thus only its complete
average is needed up to $O_A(Y^{-A})$ for each fixed $A$.
Indeed, expand in finite Fourier series. The number of
frequencies, the normalization factor $Pm^2$ for the
lattice and the Fourier mass all grow at most polynomially.
In a nonzero frequency the length divided by the period
exceeds $L^{54}$ by a fixed power of $Y$, so repeated
summation by parts gives any required saving. The smooth
weight has bounded normalized integral. The normalizing
sum for each shift is comparable to $J_*$.

In the complete average the density $1/(Pm^2)$ cancels
the lattice normalization. By the Chinese remainder theorem
$X_g,X_{g'}$ are uniform independent, and the two groups
of four differences have independent uniform steps along
the two axes. For completeness write $x_1,x_2$ for the
two coordinates in the field. The product is zero when any vertex
has a zero coordinate. Otherwise divide the
steps on the two axes by $x_1,x_2$ respectively. The phase
becomes
\[
 \frac{C B(\mathbf a)B(\mathbf b)}{x_1x_2},\qquad
       B(\mathbf a)=
        \sum_{\omega\in\{0,1\}^4}\frac{(-1)^{|\omega|}}
                                             {1+\omega\cdot\mathbf a}.
\]
The numerator polynomial after clearing denominators is
nonzero for $P>5$ since $B(1,1,1,1)=1/5$. Its zeros have
density $O(1/P)$ by the polynomial root bound in fixed
dimension. Off the zeros the average over the two units
$x_1,x_2$ has modulus $1/(P-1)$. This proves the complete
bound $O(1/P)$ and hence the asserted pair estimate.
\hfill$\square$

\section{The constant frequency and the two other factors}\label{sec:constant}

It remains to estimate $h=0$ in \eqref{eq:fibre}.
Opening the period on both coordinates of $x$ and summing
the costs of a truncated M\"obius inversion would lose too
much here. Instead we keep one coordinate in the weight
on the fourth form. We also retain the divisibility of
the third and fourth arguments.

\subsect{One periodic coordinate}
Write $B/m=\beta/d$ with $(\beta_1,\beta_2,d)=1$, allowing
$d=1$. Apart from the linear phase $e_m(cA\cdot x)$ the
weight at zero is
\[
           \mathcal B(x)=\ind_{\beta\cdot x=0\bmod d}\,
                        e_d(\beta\cdot b(x)).
\]
On classes unimodular modulo $d$ take any $b(x)$ of determinant
$D_0$ with $x$ modulo $d$. This is well defined since all
choices differ by a multiple of $x$ and the phase is used
only when $\beta\cdot x=0\bmod d$. Extend by zero off these
classes. This agrees with the original weight on primitive
$x$.

Write $\lambda_i(v)=a_i\nu_i(v)/D_i$ where $\nu_i$ has
primitive integral coefficients, $a_i\ne0$ is integral and
$1\le D_i\le L^4$. Complete $z=\nu_4(x)$ to integral
unimodular coordinates $(z,y)$. In these coordinates the
support condition is $b_1 z+b_2 y=0\bmod d$ with
$(b_1,b_2,d)=1$. Set $q=(b_2,d)$. We must have $q\mid z$,
and there are then at most $q$ admissible $y\bmod d$.
Expand only in $y$:
\begin{equation}\label{eq:oneperiod}
    \mathcal B(x)=\sum_{j\bmod d} A_j'(z)e_d(jy),\qquad
       \sum_j |A_j'(z)|^2\le\ind_{q\mid z}\,q/d .
\end{equation}
For an integral fourth argument $n_4=c\lambda_4(x)$,
the integer $z$ is determined as $D_4 n_4/(a_4 c)$.
We may therefore absorb the coefficient $A_j'(z)$ into
$F_4(n_4)$, giving it value zero if this quotient is
nonintegral.

\subsect{Divisibility and counting norms}
Detect primitive $x$ by M\"obius inversion on
$b\mid x_1,x_2$ up to $J_0=L^{20}$. The tail costs
$O(R^2/J_0)$ before integration over $t$, by counting
multiples in the box with $x\ne0$. After integration over
length $O(M/R)$ it costs $O(Y^2L^{-18})$.
When $b\le J_0$ we can impose on $n_i=c\lambda_i(x)$ the
additional tests
\[
                      b\mid D_3 n_3,\qquad
                      \lcm(b,q)\mid D_4 n_4 .
\]
Indeed $b\mid\nu_i(x)$, and $q\mid\nu_4(x)$ is forced by
\eqref{eq:oneperiod}. Denote by $f_3,f_{4,j}$ these
restricted functions, with the coefficient in
\eqref{eq:oneperiod} included in the latter. With
normalized quadratic norms on $\F_{p_0}$,
\begin{equation}\label{eq:twoothers}
 \norm{f_3}_2\ll\sqrt{\frac{(b,D_3)}b},\qquad
 \sum_{j\bmod d}\norm{f_{4,j}}_2
   \ll\sqrt{\frac{q D_4}{\lcm(b,q)}}=\sqrt{\frac{D_4(b,q)}b}.
\end{equation}
For the latter bound apply Cauchy's inequality in $j$
and then \eqref{eq:oneperiod}, counting the possible
multiples among centred representatives.
Here $bq\le L^{38}<p_0$.

\subsect{Completing in the plane}
At fixed $t$, the smooth real tests in $I_0$ are averages
of half-plane tests. Include the integrality and centred
size of all four arguments and keep the divisibilities
$b\mid x_1,x_2$. Cover the box for $x$ by disjoint translates
of a complete square modulo $p_0$, at cost
$O((1+R/p_0)^2)$ squares. On each square the four
functions can now be evaluated on the reductions of their
rational forms modulo $p_0$. This uses the original size
tests, in particular for the identity determining $z$.

All remaining tests and phases on each square have Fourier
mass $\les1$ on $\F_{p_0}^2$. Here are details for the
half-planes, as in \cite[\S5]{Zhou}. On a fixed square any
linear separation of its integer points can be made strict
by displacing the threshold. A nonconstant such classification
has a representation with integral coefficients and
threshold of size $Y^{O(1)}$. Indeed require margins at
least one in the three real variables consisting of the
two coefficients and the threshold. This feasible polyhedron
has no line, since the points affinely span the plane.
Take a vertex, use Cramer's rule and clear denominators.
Now expand the inequality on a cyclic group of polynomial
size large enough for the values of the integral form,
with Fourier mass $O(\log Y)$. Linear congruences expand
with mass at most one. Every resulting real linear phase
has Fourier mass $O(\log^2(2p_0))$ on the square, by
geometric summation in each coordinate. This also handles
$e_m(cA\cdot x)e_d(jy)$. Constant tests are immediate.

The independent directions remain independent modulo $p_0$
by their heights and $c\le |D|$. Each additional field
phase can be placed on the first two functions by linear
independence. Their $U^2$ and $U^3$ norms are unchanged.

\subsect{Four directions}
For four pairwise independent forms the absolute value of
the normalized average on the square is bounded by
\begin{equation}\label{eq:four}
          \norm{F_1}_{U^3}\norm{F_2}_{U^3}
                                    \norm{f_3}_2\norm{f_{4,j}}_2 .
\end{equation}
Indeed use Cauchy's inequality in the fourth form, keeping
its quadratic norm. The remaining square is a mean over
differences in the kernel of that form. For a fixed step
the average of the three differences is a Fourier sum over
a line, all three projections of which are bijective.
H\"older with exponents $4,4,2$ bounds it by the product of
the $U^2,U^2,L^2$ norms of the differences. Apply H\"older
in the step with the same exponents. Each induced step is
uniform, so \eqref{eq:norms} and
$\E_h\norm{\Delta_h f_3}_2^2=\norm{f_3}_2^4$ give
\eqref{eq:four} on taking square roots.

By \eqref{eq:twoothers}, the sum of the last two factors
of \eqref{eq:four} over $b,j$ is at most
\[
       \ll \sqrt{D_4}\sum_{b\le J_0}
          \frac{\sqrt{(b,D_3)(b,q)}}{b}\les L^2 .
\]
Here we used Cauchy's inequality and
$\sum_{b\le J_0}(b,n)/b\ll\tau(n)\log(2J_0)$.

\subsect{Three directions}
If the last two forms are proportional, combine their
weights on the fourth form, with quadratic norm at most
$\norm{f_{4,j}}_2$. Before expanding the divisibility conditions in the plane,
insert one more function. Choose $l(x)=x_1+j_0x_2$ with
$j_0\in\{0,1,2,3\}$ in a direction different from the three
given ones modulo $p_0$. On a square of side $p_0$ the
integer values of $l$ lie in an interval of length $O(p_0)$.
Let $f_*(z)$ indicate the residues modulo $p_0$ of the
multiples of $b$ in this interval. Then $f_*(l(x))=1$
whenever $b\mid x_1,x_2$, and
$\norm{f_*}_2\ll b^{-1/2}$ since $b\le L^{20}<p_0$.
We keep both original divisibility tests. On expanding them
we can use \eqref{eq:four} with $f_*$ in the third position.
The preceding summation applies with $D_3=1$.

Including the length of integration, the total area of
the squares is
\[
     \ll (M/R)(p_0+R)^2\ll Y^2L^2
\]
since $R/M=L/c$, $c\ll L^2$ and $M\ll YL^{1/2}$.
In both cases we have the bound
$\les Y^2 L^{4-48000/2200}$ with exponent of $L$ below
$-35/2$. This gives
\eqref{eq:det} on summing over the $\les1$ possible
contents and including \eqref{eq:boundary} and the nonzero
modes. This completes the proof of Proposition~\ref{prop:det}
and hence of Proposition~\ref{prop:raw}.
\hfill$\square$

\section{The projection on small conductors}\label{sec:projection}

We prove Theorem~\ref{th:central} and Corollary~\ref{cor:sw}.
Use $R=M^{1/270}$, $W=R^{1/10}$ and $C=F+G_R$ as in
Section~\ref{sec:boxes}. Proposition~\ref{prop:raw} applies
on both dyads there after division of $F,\xi$ by majorants
$Y^{o(1)}$ at least one, by the divisor bound and
Lemma~\ref{lem:compare}. Thus the progression sum for $F$
saves a fixed power of $Y$. We follow the projection argument
of \cite{Column,Complements,Zhou} for the other terms.

\subsect{Small conductors on the remainder}
For a character modulo $q$ of conductor $d\le W$,
separate its primitive character into at most $d$ classes
and impose coprimality to $q$ by M\"obius inversion. Each
intersection is empty or a single class, with additive
Fourier mass one. By Lemma~\ref{lem:additive},
\[
                     \abs{\sum_m F(m)\chi(m)}\les M d R^{-1/2}
\]
also on the restricted support, by the interval Fourier
bound. Since at most $W\tau(q)$ characters occur, the total
cost of $P_{q,W}$ on $F,\xi$ is $\les MN W^2 R^{-1/2}$.

For coefficients on scales $M,N$ with counting quadratic
norms bounded by $\sqrt M,\sqrt N$ times a fixed logarithmic
power, the total contribution of characters with conductors
$D<d\le2D$, after absolute values for each character, is
\begin{equation}\label{eq:ls}
         \ll(\log Y)^{O(1)}
             (MN/D+\sqrt{MN}D+M\sqrt N+N\sqrt M).
\end{equation}
Indeed, write $q=dj$ and insert coprimality to $j$ in
each sequence. For fixed $j$, using
$1/\ph(dj)\ll\log Y/(Dj)$, Cauchy's inequality and the
multiplicative large sieve \cite[Theorem~7.13]{IK}
give the bound
\[
           \ll \frac{(\log Y)^{O(1)}}{Dj}
                         \sqrt{(M+D^2)(N+D^2)MN}.
\]
Sum in $j$. For pointwise bounds $Y^{o(1)}$ the same
estimate holds with $Y^{o(1)}$ replacing the logarithmic
power. In particular we may change $P_{q,W}$ on $G_R,\xi$
to $P_{q,R}$ with a power saving by summing $W<d\le R$.

\subsect{The mean of a single rational phase}
Each term of \eqref{eq:model} has a rational phase $e_k(hm)$
with $k\le R$, $(h,k)=1$. As in Section~\ref{sec:model},
the sum over the terms of the suprema and total variations
of the envelopes is $\les R^3$. Thus by partial summation
we may estimate one phase on any interval $I\subset(M,4M]$,
paying $\les R^3$ in all.

For fixed $(n,q)=1$, the complete means in $m$ of the
phase times $\ind_{mn\equiv a\bmod q}$ and times
$P_{q,R}(mn;a)$ are equal, both
\begin{equation}\label{eq:mean}
                         \frac1q\ind_{k\mid q}\, e_k(ha\bar n).
\end{equation}
If $k\nmid q$ the lifts cancel. Otherwise the phase on
the units modulo $q$ expands in characters induced from
$k$, all with conductor at most $R$, and orthogonality
gives \eqref{eq:mean}. When $(n,q)>1$ both expressions
vanish. For the projection the error on $I$ in using its
mean times the number of integers is
$O(R^3\tau(q)^2/\ph(q))$ for each $q,n$. Indeed after
expanding coprimality, on the multiples of each divisor
the primitive character times the phase has period at
most $R^2$ in the new variable. This costs $\les N R^6$
in total including partial summation.

For the progression use additive orthogonality. After
subtracting the same mean, the sum on $m,n$ is
\begin{equation}\label{eq:inversephase}
 \sum_{\substack{j\bmod q\\j/q\not\equiv h/k\bmod1}}
       K_q(aj) w_q(j),\qquad
 \begin{aligned}
      K_q(b)&=\sum_{(n,q)=1}\xi_n e_q(b\bar n),\\
      w_q(j)&=q^{-1}\sum_{m\in I}e((h/k-j/q)m).
 \end{aligned}
\end{equation}
Write $\ell=kj-hq$ with $-kq/2<\ell\le kq/2$. We have
$|w_q(j)|\ll k/|\ell|$ for $\ell\ne0$, and
$\sum_j|w_q(j)|\ll M/q+\log(2q)$ by geometric summation.

\subsect{Using a fixed numerator}
We use Bettin and Chandee \cite[Theorem~1]{BC} as in
\cite[\S10]{Zhou}. Write $q=zq'$ with $z$ supported on
the prime divisors of $k$ and $(q',k)=1$.
For fixed $k$ there are $\les1$ possibilities for $z$,
by the same Rankin estimate as in Lemma~\ref{lem:twocount}.
The terms with $z>Y^{0.02}$ cost
$\les QN(1+M/Q)Y^{-0.02}$ per phase by counting multiples.

Otherwise fix $z$, $\ell\ne0$ and a unit class of $n\bmod z$.
Absorb the part of $e_q(aj\bar n)$ modulo $z$ into the
coefficient on $q'$. Since $kj\equiv\ell\bmod q'$ the
remaining phase is
\[
                          e_{q'}(a\ell\,\ov{zkn}).
\]
Choose coefficients of modulus one on the moduli to realize
absolute values in \eqref{eq:inversephase}. After extracting
$O(k/|\ell|)$, all remaining conditions on $j$ and weights
$w_q(j)$ belong to the coefficient on $q'$.
The two variables $zkn,q'$ have ambient scales
$U_1=zkN$, $U_2=Q/z$, with
\[
            U_1U_2\le Y^{2.004},\qquad
            U_1+U_2\le Y^{1.024},\qquad
            |a\ell|\ll_a kQ\ll U_1U_2 .
\]
The product of the counting quadratic norms is
$\les\sqrt{NQ}/z$, by the class of $n$ and the number
of $q'$. Apply \cite[Theorem~1]{BC} with the numerator
variable supported on the singleton $1$ and parameter
$a\ell$. Apart from the norms and a subpower factor,
the bound is
\[
    \ll (U_1U_2)^{7/20}(U_1+U_2)^{1/4}
              +(U_1U_2)^{3/8}(U_1+U_2)^{1/8}
                      \ll Y^{0.958}.
\]
The $z$ classes cancel the saving $1/z$ in the norms.
Summing in $z,\ell$ and including partial summation, the
cost here is $\les Y^{1.959}R^4\ll Y^{1.975}$.
Since $E\le Y^{1/48000}$ and $R^3\le Y^{0.01112}$,
the discarded large $z$ also save a power after summation.
This proves Theorem~\ref{th:central}.

\begin{proof}[Proof of Corollary~\ref{cor:sw}]
Apply \eqref{eq:ls} to $C,\xi$ with logarithmic losses
by the divisor moments. It handles conductors between
$(\log Y)^{B_1}$ and $W$ with the required precision if
$B_1$ is large enough. Below this, write $q=dj$ with
$1<d\le(\log Y)^{B_1}$. Fix two of $u,v,n$ and apply
\eqref{eq:sw} to the remaining sequence with $h=j$,
twisted by the primitive character modulo $d$.
Its mean is zero, so the cost per character after summing
the other variables is
$O_H(d\tau(j)^B Y^2(\log Y)^{-H})$ for every fixed $H$.
Here all three lengths are polynomial in $Y$.
There are at most $d$ such primitive characters. The sum
with the factor $1/\ph(dj)$ is at most
\[
       \ll_H Y^2(\log Y)^{1-H}
             \sum_{d\le(\log Y)^{B_1}} d
                   \sum_{j\le 2Q}\tau(j)^B/j ,
\]
which suffices. Only $P_{q,1}$ remains.
\end{proof}

\subsect{The model in a varying class}
One part of the proof permits a separate choice of residue
at every modulus. We record this to locate the fixed-class
requirement in the estimate for a general weight. The
following argument uses \cite[Theorem~2.1]{Pouly2026NumeratorsVtwo}
and is independent of the preceding proof for primes.

\begin{prop}\label{prop:vary}
In Theorem~\ref{th:central} replace $C$ by $G_R$
restricted to $(M,4M]$, where $R=M^{1/270}$. Then
\[
  \sum_{q\sim Q}\max_{(a,q)=1}
       \abs{\sum_{m,n}G_R(m)\xi_n
         \big(\ind_{mn\equiv a\bmod q}-P_{q,R}(mn;a)\big)}
                                 \ll Y^{2-0.001}.
\]
\end{prop}

\begin{proof}
Use \eqref{eq:inversephase} for a choice $a=a_q$ at each
modulus. If $d=q/(q,j)\le D_0=Y^{1/40}$, then the
nonzero distance in \eqref{eq:inversephase} is at least
$1/(kd)$, so $|w_q(j)|\ll kd/q$. There are at most
$D_0\tau(q)$ such $j$. The cost is $\les NkD_0^2$
per phase. For the rest $q/(q,a_q j)=d>D_0$.
By \cite[Theorem~2.1]{Pouly2026NumeratorsVtwo} the counting
quadratic norm over $q\sim Q$ of the maximum of $|K_q(b)|$
for $q/(q,b)\ge D_0$ is
\[
        \les \sqrt Q\,N
               \big(Q^{-1/80}(Q/N)^{1/5}+N^{-1/34}+D_0^{-1/2}\big).
\]
Multiply by $O(\sqrt Q(\log(2Q)+M/Q))$ by Cauchy's inequality.
Since $Q/N\ll Y^{1/24000}$ this gives the stated result
even after the factor $\les R^3$ and the projection error.
Proposition~\ref{prop:raw} still requires the fixed integer
$a$ in the count for the remainder.
\end{proof}

\section{From central products to primes}\label{sec:primes}

We finish the proof of Theorem~\ref{th:primes}. Here $a\ne0$
is fixed. We use the reduction to prime products of
\cite[\S12 and Appendix~B]{Complements}, based on
\cite{Profiles,Column}. We include the details, with
the margins required for our larger exponent. Choose fixed
parameters
\[
  \eta<\theta_0<\delta<\rho/48000,\qquad 0<\rho<1/2 .
\]
This is possible since $\eta<1/96000$.
Throughout the prime reduction, including
Appendix~\ref{sec:intervals}, write
\[
  L=\log x,\qquad z=x^{0.16},\qquad
  z_0=\exp(L/(\log L)^3).
\]
Put $H(w)=\ind_{w>1}\ind_{P^-(w)>z}$,
where $P^-$ denotes least prime factor and $P^-(1)=\infty$.
For $x<w\le y\le2x$ write
\[
 D_q(f)=\sum_{x<w\le y} f(w)
       \left(\ind_{w\equiv a\bmod q}
                  -\frac{\ind_{(w,q)=1}}{\ph(q)}\right).
\]
We work with moduli in a dyad
\begin{equation}\label{eq:qrange}
     \tfrac12\sqrt x\, L^{-B_1}\le Q\le x^{1/2+\theta_0},
                  \qquad q\sim Q,\quad (q,a)=1,
\end{equation}
where $B_1$ is fixed. Call a discrepancy negligible if
the sum of its absolute values over these moduli is
$\ll xL^{-A}$ for each fixed $A>0$, uniformly in the
common endpoint $y$. Constants can depend on $A,B_1,a,\delta$.
The lower part of the range for primes will follow directly
from Bombieri--Vinogradov. We can bound the sum on a subset
of a dyad by that on the whole dyad.

\subsect{Rough factors and boundaries}
On $w\le2x$ the convolution logarithm of $\ind_{\{1\}}+H$ is
\begin{equation}\label{eq:primeid}
             \sum_{j=1}^6\frac{(-1)^{j-1}}j H^{*j},
\end{equation}
since $z^7>2x$ for sufficiently large $x$. By the Euler
product, its value is $1/r$ at $p^r$ for $p>z$ prime
and zero otherwise. On our interval it differs from the
prime indicator only on large prime powers of exponent at
least two. Even all multiples of squares $p^2$ with $p>z$
have count $\ll x/z$. They have negligible discrepancy
with any fixed divisor weight, since each $w$ costs at most
\begin{equation}\label{eq:pointcost}
             \tau(|w-a|)+\sum_{q\le x}1/\ph(q)\le x^{o(1)}.
\end{equation}
Here $w\ne a$ for large $x$.

The $j$ factors in \eqref{eq:primeid} are ordered. We impose
a bounded number of inequalities on their monomials, including
the total product and an order by size when desired. Break the
variables into dyads and then intervals of ratio $1+L^{-B}$,
taking $B$ sufficiently large. Boundary boxes contribute
$O(xL^{-B+O(1)})$ tuples in total, since for each boundary
one coordinate with nonzero exponent is confined to a
relative interval of length $O(L^{-B})$ after fixing the others.
Every length scale is at least a fixed power of $x$.
If $T_0$ tuples of product $w\asymp x$ are removed with
divisor-bounded multiplicity, the cost is
\begin{equation}\label{eq:lossbox}
                       \ll \sqrt{xT_0} L^{O(1)}
\end{equation}
by Cauchy's inequality on the tuples in \eqref{eq:pointcost}
and the fixed moments of the divisor function, using Cauchy
again for multiplicities and shifted factors. This proves
negligibility for sufficiently large $B$ at any desired
precision. The remaining boxes number $L^{O_B(1)}$, so we
can ask for greater precision on each of them.

\subsect{Siegel--Walfisz on a group of factors}
On any retained box, grouping a nonempty collection of
coordinates yields a sequence $c(n)$ of bounded multiplicity,
since the integers have only boundedly many prime factors.
On any covering dyad of
scale $N$ we have \eqref{eq:sw} with $B=1$.
Indeed write one
factor as $pv$ with $p=P^-(pv)>z$, so $p\le P^-(v)$.
Fixing $v$ and all other coordinates leaves an interval
of primes. If the remaining product is not coprime to $hd$
then both terms vanish. Otherwise for $d$ up to any fixed
power of $\log N$ apply Siegel--Walfisz for primes
\cite[Corollary~5.29]{IK}, excluding primes dividing $h$
at cost at most $\tau(h)$ per choice. Those remaining
products have bounded multiplicity and size $O(N/z)$,
and their reciprocal sum costs at most a logarithm. All
prime scales are polynomial in $N$. For larger $d$ use
bounded multiplicity and $1/\ph(d)\ll d^{-1/2}$.
This proves \eqref{eq:sw} with a sufficiently high threshold
between the cases.
\subsect{Lowering the sifting limit in a coordinate}
We can replace any selected $H$ factors by $\ind_{P^-\ge z_0}$
on their intervals at negligible discrepancy. Change them
one at a time. In the difference write the changed factor
as $pv$ with
\[
              z_0\le p\le z,\qquad p\le P^-(v),
                       \qquad p\ \text{prime}.
\]
It was on an interval above $z$, so this is exact.
On each dyad $p\sim N$ subdivide $p$ alone with ratio
$1+L^{-B'}$ to separate $p\le P^-(v)$ and membership
of $pv$ in the given interval. At fixed $v$ and other
coordinates the ambiguous endpoints cost $O(N L^{-B'}+1)$
integers, since the restrictions on $p$ give an interval.
The number of possible remaining tuples is
$\ll(x/N)L^{O(1)}$ per dyad. As $N\gg z_0$, the cost is
negligible by \eqref{eq:lossbox} for $B'$ sufficiently large.

Group $v$ and the remaining factors into a single
divisor-bounded sequence on a bounded number of dyads.
The other sequence is the indicator of primes on a subinterval
of $(N,2N]$. It satisfies \eqref{eq:sw} at scale $N$
by the same argument with $\log N$ throughout, also for
$N\gg z_0$ below a fixed power of $x$. Apply Fouvry and
Radziwi\l\l{} \cite[Proposition~8.1(iii), (57)]{FR} to these
two sequences with product of dyadic scales $X'\asymp x$.
For example, their loss parameter can be $10^{-4}$. Indeed
\[
 \exp((\log X')^{10^{-4}})\le N\le (X')^{101/630-10^{-4}},
 \qquad Q\le (X')^{53/105-10^{-4}},
\]
and the residue is fixed. The divisor majorants can be taken
to be fixed higher divisor functions by counting the factorizations.
The replacement follows on summing the boxes.

\subsect{Three estimates away from the centre}
Take logarithms to base $x$ of the factors of a tuple in
a retained box. The corresponding dyadic scales agree up to
bounded factors, which can be absorbed in all the strict
margins below. Write $\theta=\log_x Q$. Group the factors
into three nonempty blocks of scales $K,L',M'$ and exponents
$k,l,m'$. Write $s'=k+l$. We only use the following tests
if $s'>1/2+\delta$. The gap from $\theta$ is then at least
$\delta-\theta_0$, up to $O(1/\log x)$, and
$K L'M'\asymp x$. Each test implies negligible discrepancy.
\begin{enumerate}
\item[(i)] If $s'\le0.565$ and $k,l\ge0.16$, take
$k\ge l$ by exchange and use \cite[Lemma~8.6]{MayI}.
We have $L'\le K\le(KL')^{3/4}$, arranging the lengths
in that order, since $l>s'/4$ with room to spare.
Also $s'<4/7$ and $\theta<127/224$ with fixed margins.
\item[(ii)] If $l$ is a single coordinate and
\[
             3k-l+\theta<0.99,\qquad k-l+2\theta<0.99,
\]
lower its sifting limit and apply \cite[Lemma~8.5]{MayI},
from \cite[Theorem~5*]{BFII}. The other two blocks may keep
their original coefficients.
\item[(iii)] If
\[
  k+\theta<0.97,\quad s'+\theta/7<0.68,\quad
                       s'+3l+\theta<1.77 ,
\]
use \cite[Proposition~8.3]{MayI}, since $0.68<153/224$
and $1.77<57/32$.
\end{enumerate}
In (i) and (iii) both blocks are supported on integers with
least prime exceeding $z_0$, and \eqref{eq:sw} holds by
the preceding argument. All three tests admit a sufficiently
small fixed loss in the exponents. For the lower bound on
$Q$ in (iii), take the requested logarithmic saving larger
than $B_1+2$ as well. This works since $B_1$ is fixed in
\eqref{eq:qrange}.

\subsect{One partition suffices}
Order the logarithms to base $x$ of the actual factors as
$t_1\ge\cdots\ge t_j$. Thus $t_j>0.16$ and
$1\le\Sigma=\sum_i t_i\le1+\log_x2$. A partition is
central if both sums lie in $[1/2-\delta,1/2+\delta]$.
If it fails, one side has sum $>1/2+\delta$.

For one or two factors, or for three with $t_1\le0.41$,
we use Lemma~\ref{lem:intervals} in Appendix~\ref{sec:intervals}. For three with
$t_1>0.41$, take $k=t_3,l=t_1$. Then $t_3\le0.295+o(1)$ and
$t_1+t_3\ge(\Sigma+t_3)/2\ge0.58$ since $t_2\le t_1$.
Thus (ii) applies.

For four factors use the partition
$(t_1,t_4)\mid(t_2,t_3)$. Since
$t_2+t_3\le 2(\Sigma-t_4)/3\le0.56+o(1)$,
a sum above $0.565$ must be $t_1+t_4$.
In this case $t_4\le(\Sigma-0.565)/2$ and $t_1>0.347$ for
large $x$. Test (ii) applies with $k=t_4,l=t_1$.
If the larger sum is in $(0.5+\delta,0.565]$, use (i).

For five use $(t_1,t_2)\mid(t_3,t_4,t_5)$. The first side
has sum at most $0.52+o(1)$ so (i) applies if this sum
exceeds $1/2+\delta$. If the second sum exceeds this
threshold, take $k=t_3+t_4,l=t_5$. We have
$s'\le0.6+o(1)$, $l\le0.2+o(1)$ and
$k\le0.44+o(1)$, giving (iii).

For six, take $(t_1,t_2,t_3)\mid(t_4,t_5,t_6)$. Each triple
sums to at most $0.52+o(1)$. If necessary apply (i) to the
larger side with two factors grouped against one.
Thus only central partitions into groups of at least two
factors each remain. All comparisons just used are among
the allowed monomial cuts.

\subsect{Applying the central estimate}
Fix a retained box and a
partition. In the group of greater scale let $u$ be one coordinate and $v$
the product of all remaining coordinates of that group.
Let $n$ be the product of the other group. The resulting
coefficients are bounded, are independent of $q$ and meet
\eqref{eq:sw}. We can use covering dyads for $u,v,n$,
cutting into a bounded number of pieces if needed.
With $M=UV$, $Y=\sqrt x$ we have
\[
  MN\asymp Y^2,\qquad
  x^{1/2-\delta}\ll M,N\ll x^{1/2+\delta},\qquad
                      \min(U,V)\gg x^{0.16}.
\]
Thus $\min(U,V)\ge M^{3/10}$. By the ordering
of the groups, $M\gg Y$ and
\[
       M/Y\ll Y^{2\delta},\qquad Q/Y\le Y^{2\theta_0}.
\]
This gives \eqref{eq:size} with the amplification length
$Y^{1/24000}$, since $2\theta_0<2\delta<\rho/24000$.
Apply Corollary~\ref{cor:sw} to obtain negligible discrepancy
for this box. Summing the boxes, applying
Lemma~\ref{lem:intervals} and the three tests above, then using \eqref{eq:primeid},
gives negligible discrepancy for the prime indicator.

\subsect{Endpoints}
For the primes, replacing the coprime average by the count of
all primes on the interval divided by $\ph(q)$ costs at most
$\tau(q)/\ph(q)$ at each modulus. Sum the dyads
\eqref{eq:qrange} and apply Bombieri--Vinogradov
\cite[Theorem~17.1]{IK} for $q\le\sqrt x L^{-B_1}$,
taking $B_1$ sufficiently large. This proves the required
estimate on $(x,y]$, $x\le y\le2x$, with a common $y$,
for $q\le x^{1/2+\theta_0}$.

For the maximum on this interval take a grid with mesh at most
$xL^{-B_3}$ and $O(L^{B_3})$ points. Sum the preceding
estimates with precision increased by $B_3+2$. Between grid
points use monotonicity of both counts. For each modulus the
maximum costs at most one extra $(1+xL^{-B_3})/\ph(q)$,
bounding the increase of the reference on any grid interval.
Take $B_3>A+3$.

For \eqref{eq:bv} discard the
initial range up to $xL^{-A-5}$ by counting all integers
in a progression and using $\sum_{q\le x}1/\ph(q)\ll L$.
For the remaining dyads with left endpoint $t$ we have
$x^{1/2+\eta}\le t^{1/2+\theta_0}$ for sufficiently large
$x$. Summing their estimates proves \eqref{eq:bv}.
Partial summation gives the log-weighted prime version
with the same $\eta$. Prime powers of exponent at least
two cost $\ll x^{1/2+o(1)}$ in total by \eqref{eq:pointcost}
and the divisor bound, apart from the possibility that the
prime power equals $a$, costing $O_a(x^{1/2+\eta})$.
The prime number theorem with its classical error term
and the sum of $1/\ph(q)$ give the asserted formula for
$\psi$.

\appendix
\section{The estimates with at most three intervals}\label{sec:intervals}

\begin{lem}\label{lem:intervals}
On each box of Section~\ref{sec:primes}, one or two
factors of $H$ have negligible discrepancy. The same holds
for three if all three scales are $\ll x^{0.41}$.
\end{lem}

\begin{proof}
We use the rank-three correlation method of
\cite[Section~20]{MayI} and the composite-modulus treatment
in \cite[Section~3]{ClaudeI}, as in \cite[Section~7]{Profiles} and
\cite[Appendix~B]{Complements}.
Here simple losses for small bad parts suffice.

Lower all sifting limits as in Section~\ref{sec:primes}.
For $j\le3$ expand the $j$ resulting indicators by
inclusion-exclusion, retaining only divisors $d_i\le x^{10^{-6}}$
made up of primes below $z_0$. With $\vartheta=1/\log z_0$,
the sum of reciprocals of discarded divisors in one coordinate is
\[
  \le \exp(-10^{-6}(\log L)^3)
                   \prod_{p<z_0}(1+p^{\vartheta-1})
       \ll \exp(-10^{-6}(\log L)^3)L^{O(1)} .
\]
This follows from Mertens' estimate. Counting multiples also
for the other divisors costs only powers of $L$, and
\eqref{eq:lossbox} applies with the extra divisor multiplicities.
In the retained terms divide the intervals by the $d_i$
and use the class $b=a\ov{\prod_i d_i}\bmod q$.
If some $d_i$ is not invertible, both counts vanish.

One interval costs $O(1+\tau(q)/\ph(q))$ per modulus,
by counting and Möbius inversion. For two intervals completion
gives $O(q^{1/2+o(1)})$ by the Weil bound for Kloosterman
sums \cite[Corollary~11.12]{IK}. Indeed the terms with a
zero frequency cancel. The nonzero ones are bounded in total by
a constant times
\[
  \sum_{1\le h,k\le q}
     \frac{\tau(q)\sqrt q\,(h,k,q)^{1/2}
                     +(h,q)(k,q)/\ph(q)}{hk}
                  \ll q^{1/2+o(1)}.
\]
Both bounds allow the required summations over divisors and
moduli.

\subsect{Three intervals}
Write $q=fr$ where $f$ is the product of the exact prime
powers of exponent at least two in $q$, so $r$ is squarefree
and $(r,f)=1$. Omit $f>x^{0.001}$ before the sieve expansion.
There are $O(Qx^{-0.0005})$ such moduli, since the reciprocal
sum over powerful integers $f>F$ is $O(F^{-1/2})$ by writing
$f=u^2v^3$. Their cost per modulus is $\les x/Q$ by
the divisor bound for the product of the original intervals.

Let $T_1\le T_2\le T_3$ be the divided scales. We have
$T_3\ll x^{0.41}$ and $T_1T_2\ll x^{2/3}$.
For $h\bmod q$ let $G_i(h)$ be the sum of $e_q(-hn)$
on the divided interval. Set
\[
  F_q(\mathbf h;b)=\sum_{\substack{b_1,b_2,b_3\bmod q\\
                       b_1b_2b_3\equiv b\bmod q}}
               e_q(\mathbf h\cdot\mathbf b),\qquad
  \Kl_3(t;m)=m^{-1} F_m((1,1,1);t).
\]
Fourier inversion gives the discrepancy as
\begin{equation}\label{eq:kl3}
 q^{-3}\sum_{\mathbf h\bmod q}\prod_i G_i(h_i)
            \left(F_q(\mathbf h;b)-\frac{\prod_i \mathfrak c_q(h_i)}{\ph(q)}\right).
\end{equation}
The bracket vanishes if some $h_i=0$. Otherwise the Ramanujan
term costs $\les q^{-1}$ using $|\mathfrak c_q(h)|\le(h,q)$ and
$|G_i(h)|\ll q/|h|$ on centred representatives.
Fix signs and dyads $|h_i|\sim H_i$, allowing $H_i=1/2$.
Put $B_i=\min(T_i,q/H_i)$, $\zeta_i=H_iB_i/q$.
Then $|G_i(h_i)|\ll B_i$ and $\zeta_i\le1$.

For each prime of $r$ prescribe which $h_i$ vanish modulo
that prime. There are $\les1$ patterns. Let $D$ be the
product of the primes with at least one vanishing index,
$d_i'$ the product for index $i$, and $g$ the product
for all three indices simultaneously. At $p\mid D$ the local
factor for one, two or three vanishing indices is respectively
$1,-(p-1),(p-1)^2$, by summing the remaining units.
At $m=r/D$ the factor is
$m\Kl_3(b\ov{(fD)^3}h_1h_2h_3;m)$ by the Chinese remainder
theorem. By \cite[Lemma~20.1]{MayI} and $|F_f|\le f^2$,
\[
                 |F_q(\mathbf h;b)|\les qfg .
\]
Counting multiples of $d_i'$ and using $g/\prod_i d_i'\le 1/D$
gives a contribution $\les q f D^{-1}\prod_i\zeta_i$
to \eqref{eq:kl3}. This is $\les q x^{-0.009}$ if $D>x^{0.01}$.
\subsect{Correlation on the squarefree part}
Otherwise $m\ge x^{0.488}$ for large $x$. Fix $h_3\bmod f$
so that the remaining factor at $f$ depends only on
$h_1,h_2$. Put $J=H_1H_2$, $Z=H_3$. Group by
$l=|h_1h_2|$ and $k=|h_3|$. Absorb the divisibility
conditions, the normalized local factors and $G_i/B_i$
into the coefficients. We need the bound
\begin{align}
  &\sum_{\substack{J<l\le4J,\ k\sim Z\\(lk,m)=1}}
           A_l C_k \Kl_3(tlk;m)\notag\\
  &\hspace{25mm}\les JZ
          \left(Z^{-1/2}+m^{1/4}/\sqrt J+m^{-1/4}\right),
          \label{eq:klcorr}
\end{align}
where $|A_l|\ll\tau(l)$, $|C_k|\ll1$ and $(t,m)=1$.
For $J<2$ this follows from the pointwise bound. Otherwise
apply Cauchy's inequality in $l$. Keep $(l,m)=1$ in the
second factor, majorize the interval by two nonnegative
smooth cutoffs of scales $J,2J$ and expand. The square of
the left side is
\[
 \les J\left(JZ+(1+J/m)\sqrt m
           \sum_{\substack{k,k'\sim Z\\k\ne k'}}(k-k',m)^{1/2}\right)
\]
by \cite[Lemma~20.2]{MayI} with $s=m,r_1=r_2=1$
(see \cite[Corollary~6.26]{Polymath}), using the pointwise
bound on the diagonal. Counting nonzero differences divisible
by each divisor of $m$ bounds the last sum by $Z^2 x^{o(1)}$.
This proves \eqref{eq:klcorr}.

Return to \eqref{eq:kl3} and sum over at most $f$ classes.
Since $\zeta_i/\sqrt{H_i}\le\sqrt{T_i/q}$, the bound is
\[
 \les q f^2 g\left(\sqrt{T_3/q}+\sqrt{T_1T_2}\,q^{-3/4}
                       +m^{-1/4}\right)\ll q x^{-0.028},
\]
using $f^2g\le x^{0.012}$ and $q\ge x^{1/2-o(1)}$.
Thus the total per divided box and modulus is
$O(q x^{-0.008})$. Summing over the moduli and the three
divisors costs in total
$O(Q^2 x^{3\cdot10^{-6}-0.008})$, which saves a power by
\eqref{eq:qrange}.
\end{proof}

\subsect{Acknowledgements}
I thank Runbo Li for suggesting that I study balanced
bilinear sums in a fixed residue class beyond the square-root
level without restrictions on the factorization of the
modulus, for emphasizing the case of products of primes,
and for finding and correcting the multiplicity error in
the original amplification \cite[Lemma~4.3]{LiFixed}.
I am particularly indebted to William Zhou for his preprint
\cite{Zhou}, especially the argument with a single selected
frequency for each shift and the calculation on the common
input lattice. The work of Zhaochen Pei on bilinear
uniformity and of Nempnett Thrubwell on changes of basis
for a determinant equation underlies the two parts of the proof.

\Needspace{10\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, programming
and internal reviews. No part is claimed to have been
verified and understood by a human. The accompanying
\texttt{Cubicnorm.lean} checks selected algebraic identities
and exponent comparisons in Lean 4.35.0.
The Python program \texttt{cubicnorm\_checks.py} tests finite
cases of the Fourier identities and congruences. These checks
do not establish the analytic estimates or the prime theorem.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup

\end{document}